\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dd}{\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\cE}{\mathcal E}
\title{Exact Local Thermal Replication:\\Attainment, Surface Energy, and a Gaussian Purification Penalty}
\author{Lin Tao\\ Independent Researcher, Shanghai, China\\
\small teller.lin@outlook.com \quad ORCID: 0009-0004-1291-515X}
\date{December 2026. Revision 6 (citation and disclosure update)}
\begin{document}
\maketitle
\begin{abstract}
For the massive real free Klein--Gordon field at fixed inverse temperature
and mass, we minimize global vacuum-normal-ordered energy subject to
exact reproduction of the thermal state on a causal ball of radius $R$.
The infimum over all normal finite-energy states is attained by a
centered normal quasifree state. A different, explicitly solvable problem
restricts the preparation to probability mixtures of vacuum coherent
states: its exact cost is the thermal bulk energy plus the energy of a
massive harmonic exterior extension of the random boundary field.
In one spatial dimension the excess is exactly $m C_\phi(0)$.
In three dimensions its leading coefficient per unit area is
$\frac12\int \sqrt{m^2+|p|^2}\,S_\beta(p)\,\dd^2p/(2\pi)^2$,
where $S_\beta$ is the transverse thermal field spectrum.
Neither coefficient is the unrestricted optimum: a uniform,
finite-rank squeezed Gaussian seed with compensating classical
covariance lowers the coherent minimum by a strictly positive amount
per unit boundary area for all large $R$. This construction preserves
the full thermal local state, not merely its pointwise energy.
Together with the surface-order lower bound, these results distinguish
classical from quantum covariance optimization in the continuum.
We further prove an extensive lower bound for every pure Gaussian extension: its asymptotic energy density exceeds the thermal bulk density by at least the mass times the thermal particle density. Thus the attaining unrestricted Gaussian minimizers are necessarily mixed for large balls. A new same-Fock remote purification construction attains the pure Gaussian bulk density with that penalty exactly, while unrestricted pure states reproduce the complete local marginal with infimal energy at most the mixed minimum plus one mass. Exterior low-momentum CCR modes with energy-controlled Bogoliubov implementation carry either a Gaussian modewise purification or a one-particle Schmidt label. In a separate massless free-scalar construction in spatial dimension at least three, pure and mixed local-energy infima coincide at every bounded region, even for normal finite-energy inputs with infinite expected particle number. The Gaussian-restricted infima also coincide for centered local constraints admitting normal Gaussian finite-energy extensions. Soft narrow-band exterior packets and two-sided infrared form estimates establish this without a zero-mass substitution. For the same massless thermal target we further prove equality of the unrestricted, normal quasifree and energy-weighted covariance infima for spatial $d\ge3$, with attainment of the weighted relaxation. An exact exteriorization and deletion of the entire soft band yields an optimizer-specific infrared energy tail of order $O(\lambda^{d-2})$. This makes every relaxed minimizing covariance normally realizable in vacuum Fock space for $d\ge4$, giving a centered normal quasifree unrestricted minimizer. Normal attainment in $d=3$, and pure attainment, are not established. The existence, sign and coefficient of a limiting unrestricted signed
surface excess in the massive problem remain open.
\end{abstract}

\section{Problem and main result}
Use the vacuum Fock representation on the real free scalar field in
$d=1$ or $3$ spatial dimensions, with $m,\beta>0$ fixed,
$\omega=(-\Delta+m^2)^{1/2}$ and $H=d\Gamma(\omega)$.
The Fourier measure is $\dd^dk/(2\pi)^d$.
Set $n(k)=(e^{\beta\omega(k)}-1)^{-1}$ and
\[
 \rho_\beta=\int \omega(k)n(k)\,\frac{\dd^dk}{(2\pi)^d},\qquad
 C_\phi(x)=\int e^{ik\cdot x}\frac{n(k)}{\omega(k)}
       \,\frac{\dd^dk}{(2\pi)^d}.
\]
Write $B_R=\{|x|<R\}$, $A_R=|\partial B_R|$ (two in $d=1$).
Let $E(R)$ be the infimum of $\Tr(\Gamma H)$ over normal finite-energy
states with the exact centered $\beta$-KMS restriction on the diamond
$|t|+|x|<R$. The time-slice property makes this equivalent to equality
on all compactly supported Cauchy-data Weyl operators in $B_R$.
Let $E_{\rm coh}(R)$ restrict the same infimum to probability mixtures
of vacuum coherent states; the probabilities need not be Gaussian.
The relevant thermal excess Cauchy covariances are
$D_\phi=\omega^{-1}n$, $D_\pi=\omega n$, with zero mixed covariance.

\begin{theorem}\label{thm:main}
For each $R>0$, $E(R)$ is a minimum, attained by a centered normal
quasifree state. The coherent-mixture minimum is also attained and is
\begin{equation}\label{coh}
 E_{\rm coh}(R)=\rho_\beta |B_R|+
 \frac12\,\mathbb E\langle F_R,\Lambda_R F_R\rangle_{\partial B_R},
\end{equation}
where $F_R$ is the trace on the boundary of the centered
classical field of covariance $D_\phi$ and $\Lambda_R$ is the
positive exterior Dirichlet-to-Neumann operator for $-\Delta+m^2$.
For $d=1$ its excess is $m C_\phi(0)$ for every $R>0$.
For $d=3$,
\begin{equation}\label{coef}
 \lim_{R\to\infty}\frac{E_{\rm coh}(R)-\rho_\beta |B_R|}{4\pi R^2}
 =\frac12\int_{\R^2}\sqrt{m^2+|p|^2}\,
 S_\beta(p)\frac{\dd^2p}{(2\pi)^2},
\qquad
 S_\beta(p)=\int_\R\frac{n(p,q)}{\sqrt{m^2+|p|^2+q^2}}
                  \frac{\dd q}{2\pi}.
\end{equation}
There are $c>0,R_0<\infty$ (dependent on $m,\beta,d$)
such that
\begin{equation}\label{gap}
 E(R)\le E_{\rm coh}(R)-c A_R,\qquad R\ge R_0.
\end{equation}
In addition $E(R)\ge\rho_\beta|B_R|-C A_R$ for all large $R$.
\end{theorem}

The surface-order lower bound is proved in Section~\ref{sec:surface-lower}; the $O(A_R)$ coherent upper bound follows from the explicit coherent exterior construction in Sections~\ref{sec:coherent-prep}--\ref{sec:planar-coefficient}. These arguments incorporate the corresponding estimates of the earlier version of this same research draft.
The unrestricted minimum and the strictly surface-order failure of
the optimal coherent ansatz are the new discriminating statements.
General quasifree representability is established theory
\cite{bach}; here it is used with the fixed local thermal constraint,
energy compactness in the covariance variables, and an explicit
nonclassical competitor. No assumption of pure-state optimality is made.

At zero mass the positive-mass number estimate no longer holds.
Section~\ref{sec:massless} proves the separate pure/mixed infimum
equalities directly in the massless vacuum representation.
Theorem~\ref{ir:theorem} in Section~\ref{ir:sec} then shows, for
the same exact thermal restriction at fixed $R,\beta>0$, equality
of the unrestricted normal, centered normal quasifree and
energy-weighted covariance infima in spatial $d\ge3$, with a
minimum in the weighted problem. For $d\ge4$ all relaxed optimal
covariances have finite unweighted particle trace and are realized
by centered normal quasifree minimizers. For $d=3$ normal attainment
remains unresolved. Neither theorem asserts pure attainment.

\section{Reduction to covariance and attainment}
\begin{lemma}\label{lem:rep}
A centered admissible bosonic covariance with finite positive
one-body particle matrix $\gamma$ of finite trace is represented by a
normal centered quasifree state. If $\Tr(\omega^{1/2}\gamma\omega^{1/2})$
is finite, this state has that mean energy.
\end{lemma}
\begin{proof}
Admissibility means the real symmetrized covariance satisfies the
CCR uncertainty inequality, equivalently the generalized particle
matrix has the usual positive block form
$\left(\begin{smallmatrix}\gamma&\alpha\\
\alpha^*&1+\bar\gamma\end{smallmatrix}\right)\ge0$ with symmetric
pairing $\alpha$, using the creation-annihilation convention.
For completeness, compress to the first $j$ modes of any real
orthonormal basis. The finite-mode uncertainty inequality supplies
a centered Gaussian density operator (by symplectic diagonalization).
Its marginals are consistent because the Weyl characteristic is
the exponential of the compressed quadratic form. Embed these states
in the full Fock space by assigning vacuum to the complementary modes.
For $l>j$, the probability of non-vacuum in modes $j+1,\dots,l$
is at most $\Tr((P_l-P_j)\gamma)$. Projection to their joint vacuum
changes the density operator by trace norm at most
$2\sqrt{\epsilon}+\epsilon$ where $\epsilon$ is that probability
(the estimate follows by block decomposition or purification).
The projected state is a possibly subnormalized state on the first
$j$ modes tensored with vacuum; its first marginal differs from the
unchanged Gaussian marginal by trace norm at most $\epsilon$.
Consequently the embedded states are Cauchy in trace norm.
Their normal limit has the desired characteristic on finite-mode
Weyls, hence on all Weyls by strong continuity and boundedness of
the covariance. Quadratic moments are the specified ones by the
Gaussian spectral laws and polarization. The formula for energy
follows by monotone positive one-particle form approximation and
second quantization. This also proves the required infinite-mode
normality without a finite-volume limit.
\end{proof}

For any finite-energy feasible state, average it with its image
under Fock parity. The marginal is unchanged, the mean is zero,
and the energy is unchanged. Its one-body particle matrix is
positive with $\Tr\gamma\le\Tr(\Gamma H)/m$. The full finite
covariance is bounded on the real one-particle space by the
number bound and Cauchy--Schwarz for creation-annihilation
operators. Lemma \ref{lem:rep} gives a centered normal quasifree
state with the same energy and covariance. Every local Weyl
has the original thermal Gaussian characteristic since its
variance has been preserved. Thus the new state is feasible.
This step is not a claim that the original state is Gaussian.

Take a minimizing sequence of such centered states; the coherent
competitor below makes its energies bounded. The positive
$\gamma_j$ and pairing matrices $\alpha_j$ are uniformly bounded
(the latter by block positivity), so a subsequence converges
in the weak operator topology, using separability and diagonal
extraction. Positivity of the uncertainty block is preserved
on every vector, and $\Tr\gamma\le\liminf\Tr\gamma_j<\infty$.
The energy form is lower semicontinuous: for instance
$\Tr(\omega^{1/2}\gamma\omega^{1/2})$ is the supremum of sums
$\sum_{i=1}^k \langle\omega^{1/2}e_i,\gamma\omega^{1/2}e_i\rangle$
over finite orthonormal families in the form domain.
For each fixed local Weyl its real variance converges by weak
operator convergence of both blocks; it is therefore exactly
thermal in the limit. Apply Lemma \ref{lem:rep} to the limit,
which attains the minimum. This proof uses $m>0$ to control
the number and does not require compact spatial resolvent.
It yields an exact convex covariance formulation, not a
closed-form solution of its optimum.

\section{The optimal coherent preparation}\label{sec:coherent-prep}
A coherent displacement by real classical Cauchy data $(f,g)$ has
energy
\[
 \cE(f,g)=\tfrac12\int_{\R^d}
 (|\nabla f|^2+m^2 f^2+g^2)\,\dd^dx.
\]
A finite-energy mixture thus has almost surely data in
$H^1(\R^d)\oplus L^2(\R^d)$ and integrable $\cE$.
For any compact Cauchy smearing inside the ball its Weyl
characteristic is the vacuum characteristic multiplied by the
classical characteristic of the shift. Since the vacuum factor
is nonzero, exact equality with the KMS characteristic forces
the entire restricted shift law to be the centered Gaussian
law of $D_\phi,D_\pi$ and zero mixed covariance. Equality
on finitely many tests determines the distribution-valued law,
and hence the $H^1(B_R)\oplus L^2(B_R)$ law when embedded there.
Thermal excess covariances have all polynomial moments in
momentum, so the classical restrictions have smooth versions
and finite mean Sobolev energy on the bounded ball.
Their expected interior energy is $\rho_\beta|B_R|$.

For any prescribed interior field the exterior trace is fixed
by the global $H^1$ condition. Minimize the exterior positive
quadratic form with this trace: the unique minimizer is the
decaying weak solution of $(-\Delta+m^2)f=0$, by the
Dirichlet variational principle and strict positivity.
Its exterior energy without the factor $1/2$ is
$\langle F,\Lambda_R F\rangle$, with the outward normal of the
\emph{exterior} domain taken at its inner boundary.
The exterior momentum can be zero; discontinuity of the
momentum is allowed in $L^2$. Gluing the interior field with
its harmonic continuation lies in $H^1$, because their traces
agree. This is a bounded linear extension on the interior
energy space for fixed $R$: a bounded Sobolev extension is
an admissible competitor, and harmonic minimization cannot
increase its energy. Thus the random continuation has finite
mean energy, defines a normal coherent mixture, and achieves
the pointwise optimum. This proves \eqref{coh}, including
optimality over non-Gaussian displacement laws.

For an interval the two exterior solutions are
$F_R(\pm R)e^{-m(|x|-R)}$. Each boundary contributes
$m F_R(\pm R)^2/2$, hence the expected excess is exactly
$m C_\phi(0)$; correlations between the two endpoints do not
affect this sum.

\section{The planar coefficient of a spherical boundary}\label{sec:planar-coefficient}
Let $d=3$. On spherical harmonics of degree $\ell$, normalized
in surface measure, $\Lambda_R$ has eigenvalue $\lambda_{\ell,R}$.
The radial minimization with $z(t)=(R+t)f(R+t)/R$, $z(0)=1$,
gives by integration by parts
\begin{equation}\label{DtN}
 \lambda_{\ell,R}=\frac1R+\inf_{z(0)=1}
 \int_0^\infty \left[
 |z'(t)|^2+
 \left(m^2+\frac{\ell(\ell+1)}{(R+t)^2}\right)|z(t)|^2
 \right]\dd t.
\end{equation}
The infimum is over finite-energy real functions.
Writing $x=\ell(\ell+1)/R^2$, the upper bound from an exponential
trial is $1/R+\sqrt{m^2+x}$. Uniformly on bounded $x$,
$\lambda_{\ell,R}-\sqrt{m^2+x}\to0$: for fixed $L$ lower
bound the integral on $[0,L]$ with constant potential
$a^2=m^2+x/(1+L/R)^2$ and free endpoint at $L$.
Its minimum is $a\tanh(aL)$. Let $R$ tend to infinity,
then $L$ to infinity; $a\ge m$ makes the convergence uniform
on any compact $x$ interval.

Define the positive finite measure $\mu_R$ on $[0,\infty)$
giving mass to $x=\ell(\ell+1)/R^2$ equal to the sum of
expected squared surface harmonic coefficients of $F_R$
at degree $\ell$, divided by $4\pi R^2$. Its mass is
$C_\phi(0)$. By isotropy and the spectral theorem,
\[
 \int x^j\,\dd\mu_R(x)
 =\left[(-\Delta_{\partial B_R,y})^j C_\phi(y-y_0)
           \right]_{y=y_0},\quad j=0,1,\ldots.
\]
The identity follows from differentiating the smooth covariance
kernel (or integrating against harmonics and using its positive
spectral decomposition). At a point take tangent coordinates
$u\in\R^2$ with embedding
$y-y_0=(u,\sqrt{R^2-|u|^2}-R)$.
For each fixed derivative order, the chart metric and its
derivatives at the origin tend to the Euclidean ones, and
the embedding tends with all fixed derivatives to the tangent
plane. Consequently every moment tends to
\[
 \int_{\R^2}|p|^{2j}S_\beta(p)\frac{\dd^2p}{(2\pi)^2}.
\]
These moments determine the limiting finite measure pushed
forward by $p\mapsto |p|^2$: for $j\ge1$ they are bounded
by $C^{2j+1}(2j+2)!$ from exponential thermal decay, which gives
Stieltjes Carleman divergence. Uniform bounds on the first
and higher moments give tightness and moment convergence
along any weakly converging subsequence (use the next higher
moment for uniform integrability). Thus $\mu_R$ converges
weakly to this unique measure. Its uniformly bounded first
moment also makes $\sqrt{m^2+x}$ uniformly integrable.
Equation \eqref{DtN}'s local uniform limit and global upper
bound therefore imply \eqref{coef} via \eqref{coh}.
In particular, this is a strictly positive finite
\emph{coherent-class} coefficient, not an all-state result.

\section{A strict quantum advantage at surface order}
The essential mechanism is that an allowed squeezing variation
has quadratic vacuum energy cost but can reduce classical
extension cost to first order without altering the exact
local characteristic. We now make this uniform on growing
spheres, not just on one boundary mode.

In real one-particle coordinates the vacuum Cauchy
covariances are $\omega^{-1}/2$ and $\omega/2$.
Choose a normalized real radial packet $u$ with Gaussian
Fourier transform. For $N$ points $x_i$ on the boundary with pairwise distance
at least one (any fixed positive separation suffices), define
$u_i(x)=u(x-x_i)$ and
\[
 K=\sum_{i=1}^N |u_i\rangle\langle u_i|,\qquad
 h_i=\omega^{-1/2}u_i,\quad g_i=\omega^{1/2}u_i,\quad
 M=\langle u,\omega u\rangle.
\]
These wave functions are real and smooth. Both families
$u_i$ and $n^{-1/2}u_i$ have uniform Bessel bounds
independent of $R,N$: their Gram entries are Fourier
transforms of, respectively, $|\widehat u|^2$ and
$n^{-1}|\widehat u|^2$. Both functions are Schwartz since
$m>0$ and the Gaussian dominates the thermal exponential.
The Gram entries decay faster than every inverse power
of $|x_i-x_j|$; a separated set has at most $C(1+r)^d$
points within a ball of radius $r$. The Schur row-sum
bound proves, with constants $B,B_\beta$,
\begin{equation}\label{bessel}
 0\le K\le B I,\qquad K\le B_\beta n,\qquad
 \Tr(\omega^{1/2}K\omega^{1/2})=NM.
\end{equation}
The second inequality follows first as a bounded form
$n^{-1/2}Kn^{-1/2}\le B_\beta I$, then by conjugating
with $n^{1/2}$; it does not require $K$ to commute with $n$.

Squeeze the finite-dimensional range of $K$ with the real
symplectic transformation $(Q,P)\mapsto(e^{sK}Q,e^{-sK}P)$
for $s>0$. Since $K$ is finite rank this has an ordinary
Fock-unitary implementation (diagonalize $K$ and squeeze
each real orthonormal mode). Vacuum becomes a normal pure
Gaussian state with zero means, mixed Cauchy covariance zero,
and changed field and momentum covariances
\[
 \delta_\phi=\omega^{-1/2}V_+(s)\omega^{-1/2},\qquad
 \delta_\pi=\omega^{1/2}V_-(s)\omega^{1/2},\qquad
 V_\pm(s)=\tfrac12(e^{\pm2sK}-I).
\]
Its mean energy is
$E_s=\Tr(\omega^{1/2}\sinh^2(sK)\omega^{1/2})$.
The modified classical covariance operators
\begin{equation}\label{compensate}
  \omega^{-1/2}(n-V_+(s))\omega^{-1/2},\qquad
  \omega^{1/2}(n-V_-(s))\omega^{1/2}
\end{equation}
are positive for all sufficiently small fixed $s$ independent
of the configuration. Indeed $V_-(s)\le0$, while
$V_+(s)\le s e^{2sB}K\le s e^{2sB}B_\beta n$.
Restriction of these covariance kernels to the ball gives
independent real smooth random Cauchy fields with finite mean
interior energy. This follows from thermal smoothness and
the finite-rank smooth perturbation; positivity is on all
test functions, not only on retained modes. Extend by the
same harmonic/zero rule as before. Mix displacements of
the squeezed vacuum using these random fields. The resulting
density operator is normal, centered and quasifree. Its
characteristic on every local Weyl is exactly thermal,
since \eqref{compensate} subtracts precisely the added
vacuum covariances; both field and momentum constraints hold.
The total displacement energy is additive with the squeezed
seed energy because its first moments vanish.

For real form-domain $v$ define two nonnegative quadratic forms
\begin{align*}
 a_R(v)&=\int_{B_R} \big(|\nabla\omega^{-1/2}v|^2+
                 m^2|\omega^{-1/2}v|^2\big)\,\dd^dx\\
 &\quad+\langle\operatorname{tr}\omega^{-1/2}v,
            \Lambda_R\operatorname{tr}\omega^{-1/2}v\rangle,\\
 b_R(v)&=\int_{B_R}|\omega^{1/2}v|^2\,\dd^dx.
\end{align*}
Both are bounded by $\langle v,\omega v\rangle$:
for $a_R$, the original global field is an exterior competitor.
Write $a_R[L]$ and $b_R[L]$ for the traces of these positive
forms against finite-rank real self-adjoint matrices $L$
with range in their domains, extending linearly to signed $L$.
The difference from the optimal coherent energy is exactly
\begin{equation}\label{diff}
 E_{\rm new}-E_{\rm coh}=E_s-\tfrac12 a_R[V_+(s)]
                                  -\tfrac12 b_R[V_-(s)].
\end{equation}
This identity follows by taking the expectation of the
interior-plus-harmonic quadratic energy on the modified
classical Gaussian law; the perturbation is finite rank so
every trace difference exists. For $0<s\le1$, scalar
functional calculus and \eqref{bessel} give
\[
 \sinh^2(sK)\le C s^2 K,\qquad
 -Cs^2K\le V_\pm(s)\mp sK\le Cs^2 K .
\]
Thus \eqref{diff} is at most
\begin{equation}\label{bound}
 -\tfrac{s}{2}\sum_{i=1}^N(a_R(u_i)-b_R(u_i))
          +C' s^2 NM.
\end{equation}
No triangular estimate involving $N^2$ occurs.

It remains to give a uniform strictly positive linear term.
The functions $h=\omega^{-1/2}u$ and $g=\omega^{1/2}u$
are real radial Schwartz functions and
$\int(|\nabla h|^2+m^2h^2)=\int g^2=M$.
At a boundary point of a growing ball the translated interior
converges to a half-space. By reflection symmetry, each
of these two integrals over that half-space is $M/2$.
Dominated convergence proves that the difference of the
interior integrals in $a_R(u_i)-b_R(u_i)$ tends to zero,
uniformly over the boundary by rotation (in $d=1$, reflection).
On the exterior of a sphere,
\[
 \langle F,\Lambda_R F\rangle\ge m\int_{\partial B_R}|F|^2
 \,\dd S.
\]
Indeed in radial coordinates one can drop tangential
derivatives and replace the radial Jacobian by its value
at $R$; on each ray
$\int_0^\infty(|f'|^2+m^2|f|^2)\,\dd t\ge m|f(0)|^2$
by completing the square. The same inequality holds on
the two rays of an interval. For $h_i$ centered at the
boundary, its boundary squared norm has a positive lower
limit at least
$\int_{\R^{d-1}}|h(u',0)|^2\dd^{d-1}u'$ (for $d=1$,
$|h(0)|^2$). Integrate on any bounded tangent chart and
pass to the limit, then enlarge the chart. Positivity
follows from $h(0)>0$ because its Fourier transform
is strictly positive. Hence for all sufficiently large
$R$, every summand in \eqref{bound} is at least $\eta>0$.
Choose once and for all $s$ small enough for both
\eqref{compensate}'s positivity and
$C's M\le\eta/4$. The improvement is at least $s\eta N/4$.

A maximal separated set of boundary points has
$N\ge c_d A_R$ for all large $R$: the fixed-radius ambient
balls around it cover the sphere and each cap has bounded
area. In $d=1$ one may take both endpoints for $R\ge1$.
This proves \eqref{gap}. Finite rank is allowed to grow
with $R$; every constructed state remains a density
operator of finite energy in the original vacuum Fock
space. In particular a fixed rank gain in three dimensions,
which would vanish after division by area, is not all
that the construction shows.

\section{Purity is a bulk-energy obstruction}\label{sec:pure}
The preceding minimization admits a mixed Gaussian solution
and shows that a vacuum-coherent mixture is not optimal.
A different question is whether one could instead minimize
over \emph{pure} Gaussian states, as is often done in unconstrained
quadratic variational problems. The local marginal constraint
makes this substitution fail at leading volume order, not
merely in the surface correction.

Define the positive thermal particle density
\[
 n_\beta^{\rm dens}=\int_{\R^d} n(k)\frac{\dd^dk}{(2\pi)^d},
\]
and let $E_{\rm pg}(R)$ be the same infimum as $E(R)$ but
over pure normal Gaussian states (arbitrary displacement is allowed).
An empty pure feasible set has infimum $+\infty$.

\begin{theorem}[Extensive Gaussian purification penalty]\label{pure}
In the same fixed massive field and full exact local thermal
marginal model, for $d=1,3$,
\[
 \liminf_{R\to\infty}\frac{E_{\rm pg}(R)}{|B_R|}
 \ge \rho_\beta + m n_\beta^{\rm dens}.
\]
In particular every Gaussian minimizer of the unrestricted problem
is mixed for all sufficiently large $R$. This is a lower bound on
pure Gaussian preparation, not a claim that an exact pure Gaussian
extension exists or that the displayed coefficient is optimal.
It does not bound unrestricted pure non-Gaussian extensions by the same coefficient. Section~\ref{sec:remote} resolves both existence and the sharp Gaussian bulk upper bound, and distinguishes unrestricted purity.
\end{theorem}

The proof uses bulk approximate particle modes, not a factorization
of a sharp local field algebra into an inside and outside tensor
product. The needed finite-mode factor is instead an ordinary
one-particle orthogonal decomposition of vacuum Fock space.

\begin{lemma}[Particle cost of Gaussian purification]
\label{purilemma}
Let a centered pure normal Gaussian state have finite mean particle
number on bosonic Fock space over a complex Hilbert space.
Decompose the one-particle space orthogonally as $\mathcal H_A\oplus
\mathcal H_B$, with $A$ finite rank $D$. Let $\nu_1,\dots,\nu_D$
be the symplectic eigenvalues of its reduced real covariance on $A$,
in the convention of vacuum covariance $I/2$.
Then the mean particle number on the complement obeys
\begin{equation}\label{purinumber}
 \Tr\gamma_B\ge\sum_{j=1}^D(\nu_j-1/2).
\end{equation}
\end{lemma}
\begin{proof}
We give the finite--infinite argument explicitly.
On realified quadratures write the global centered covariance
as $V$ and the canonical orthogonal complex structure as $J$,
so $J^*=-J$, $J^2=-I$. Purity of a normal quasifree state
implies $VJV=J/4$, equivalently $(JV)^2=-I/4$.
This is the standard pure Gaussian covariance identity
\cite{bach,botero}, also obtained from the vacuum by the
implementable linear symplectic transformation of a normal
pure Gaussian state. Its blocks are $V_A,V_B,C,C^*$ relative
to the one-particle decomposition (hence $J=J_A\oplus J_B$).
Finite mean particle number implies $\gamma$ trace class
and pairing $\alpha$ Hilbert--Schmidt by positivity of the
generalized density block (for instance
$\alpha\alpha^*\le (1+\|\gamma\|)\gamma$).
Therefore $V-I/2$ is compact and bounded. Purity gives a
bounded inverse for $V$, and both compressions are positive
bounded invertible.

The two diagonal identities in $(JV)^2=-I/4$ yield
\[
 -(J_A V_A)^2-I_A/4=J_A C J_B C^*,\qquad
 -(J_B V_B)^2-I_B/4=J_B C^* J_A C.
\]
The products on the right are $XY$ and $YX$ for
$X=J_A C$, $Y=J_B C^*$, with one factor finite rank.
Their nonzero eigenvalues with multiplicity coincide
(by the usual finite-rank $XY,YX$ identity, or by restricting
to generalized eigenspaces). Each left operator is similar to
$-(V_\bullet^{1/2}J_\bullet V_\bullet^{1/2})^2-I/4$.
Consequently the positive symplectic eigenvalues strictly
greater than $1/2$ agree between $A$ and $B$, counting the
usual two conjugate eigenvalues in the realified spectrum.
There are only finitely many such values on $B$.
This is the spectral part of the usual finite-dimensional
modewise Gaussian purification, and the block proof does not
need an infinite-dimensional Williamson diagonalization.

Compress $V_B$ to an increasing sequence of finite
complex-mode spaces and extend each compression by vacuum
on the remaining modes. Compactness of $V_B-I/2$ implies
operator-norm convergence to $V_B$.
Their positive square roots converge in norm, so the spectra
of the self-adjoint complexified operators
$i V_{B,l}^{1/2}J_B V_{B,l}^{1/2}$ (with vacuum extension)
converge at each isolated eigenvalue outside the vacuum spectrum,
including multiplicity. For each finite compression its
symplectic eigenvalues $\widetilde\nu_j$ obey
\[
 2\sum_j\widetilde\nu_j
 =\|V_{B,l}^{1/2}J_{B,l} V_{B,l}^{1/2}\|_1
 \le\Tr_{\rm real} V_{B,l}.
\]
The last inequality is Hilbert--Schmidt Cauchy--Schwarz,
using orthogonality of $J_{B,l}$.
Since the real covariance trace is twice the particle occupation
plus the number of complex modes,
this bounds the total excess symplectic occupation by the
actual particle occupation. Pass to the limit for the
finitely many eigenvalues above $1/2$ identified by the block
identity, and use $\Tr\gamma_{B,l}\le\Tr\gamma_B$.
This proves \eqref{purinumber}.
\end{proof}

\paragraph{Bulk particle modes and their locality error.}
We will work along any sequence $R\to\infty$ of feasible pure
Gaussian states whose energies divided by volume remain bounded;
otherwise the lower-bound claim along that subsequence is trivial.
All constants in this argument may depend on that energy bound
and the fixed $m,\beta$, but not on $R$.
A possible displacement does not interfere with the proof.
Its mean is a one-particle vector in the energy form domain
(the coherent part of the positive particle matrix has energy
no greater than the total energy). Removing it by the inverse
Weyl displacement reduces energy and preserves purity and
Gaussianity; every local field mean is zero by the prescribed
thermal marginal, so this removal leaves the local state
unchanged. Thus we may assume centered states.
Write $V_R^{\rm vol}=|B_R|$ and
$\Tr\gamma\le C V_R^{\rm vol}$ by $m>0$.

Choose a fixed unit cube $C$ and a real orthonormal basis
$f_a$ of $L^2(C)$ drawn from $C_c^\infty(C)$, by applying
Gram--Schmidt to a countable real dense smooth family.
For each fixed positive integer $D_0$ retain the first
$D_0$ functions. Tile space by the translated unit cubes
and take only cubes wholly within $B_{R-\sqrt R}$.
Their count $N_R$ satisfies $N_R/V_R^{\rm vol}\to1$ by
comparison with the inner and outer ball collars.
The translated $f_{j,a}$ are orthonormal in the global
one-particle $L^2$ space, with total rank $D_R=N_RD_0$.
Their span gives a genuine finite-mode Fock factor. Write $\Pi_R$
for this one-particle projection, not a spatial algebra projection.

For real $f$ in the chosen family the vacuum particle
operator is
\[
 a(f)=\big(\phi(\omega^{1/2}f)+i\pi(\omega^{-1/2}f)\big)/\sqrt2 .
\]
Its two test functions have noncompact tails. Choose a real
smooth cutoff $\chi_R$ equal to one on $B_{R-\sqrt R/2}$
and supported in $B_R$, with uniformly bounded derivatives
of each fixed order for large $R$. Replace the two test
functions by their products with $\chi_R$.
The resulting linear field combination is made of genuinely
local Cauchy smearings, so its entire system of quadratic
moments with any similarly localized combination equals the
thermal moments. This argument uses exact Weyl equality and
finite second moments, not spatial tensor factorization.

For any fixed retained packet, both $\omega^{1/2}f_a$ and
$\omega^{-1/2}f_a$ are Schwartz since $m>0$ and the multiplier
is smooth with polynomially bounded derivatives.
The tails from $1-\chi_R$ have arbitrarily high inverse-power
decay in $R$ in every fixed Sobolev norm, uniformly over all
selected translates (their supports are at distance at least
$\sqrt R/2$ from the cutoff). In the creation-annihilation
representation the difference between a global $a(f_{j,a})$
and the local approximation is a sum of an annihilator and
a creator with one-particle norms $O_M(R^{-M})$ for every
fixed $M$. Indeed the required two multipliers on smearing
errors are $\omega^{-1/2}$ and $\omega^{1/2}$, bounded by
the corresponding fixed-order Sobolev norms.
The usual $N^{1/2}$ and $(N+1)^{1/2}$ operator bounds then
give error $O_M((1+V_R^{\rm vol})R^{-M})$ in every pairwise
particle or pairing covariance entry, by Cauchy--Schwarz.
For the thermal covariance itself, the same error estimate
holds even without the volume factor, because $n$ is bounded
on the one-particle space. Subtract the local approximants
to obtain, uniformly over the actual bounded-energy states,
\[
 \langle f_{i,a},\gamma f_{j,b}\rangle
       =\langle f_{i,a},n f_{j,b}\rangle
                          +O_M((1+V_R^{\rm vol})R^{-M}),
 \qquad
 \alpha(f_{i,a},f_{j,b})=O_M((1+V_R^{\rm vol})R^{-M}).
\]
In particular the compressed real covariance of the actual
state differs in operator norm by $o(1)$ from the gauge-invariant
real covariance defined by the compression of $n$.
This follows by summing the entrywise bound over $O(V_R^{\rm vol})$
entries in any row, choosing $M$ larger than $2d$.
These are estimates for the actual vacuum particle modes,
not a declaration that they are exactly local.

The gauge-invariant reference covariance is between
$I/2$ and $(1/2+\|n\|)I$ and commutes with the canonical
complex structure. Its symplectic eigenvalues are the eigenvalues
of the compressed $n$ plus $1/2$.
Operator-norm proximity thus gives an $o(1)$ error
uniformly in each actual symplectic eigenvalue:
the square-root map is uniformly Lipschitz in norm on a
bounded positive interval separated from zero (use its
resolvent integral), and the self-adjoint symplectic spectrum
is norm-stable by the min-max principle.
Consequently
\[
 \sum_{j=1}^{D_R}(\nu_j-1/2)=\Tr(\Pi_R n)+o(V_R^{\rm vol}),
 \qquad
 \Tr(\Pi_R\gamma)=\Tr(\Pi_R n)+o(V_R^{\rm vol}).
\]
Lemma \ref{purilemma} applies to this actual finite-mode factor,
giving the extensive particle-number constraint
\begin{equation}\label{doubleparticles}
 \Tr\gamma\ge2\Tr(\Pi_R n)+o(V_R^{\rm vol})
 =2N_R\sum_{a\le D_0}\langle f_a,n f_a\rangle+o(V_R^{\rm vol}).
\end{equation}

\paragraph{Retaining the full thermal energy in addition.}
It remains to account for the energy above the mass without
double counting, and to recover the entire thermal bulk term
rather than just low-energy selected modes.
Choose a fixed $\epsilon>0$ and define the real Fourier
multiplier
\[
 w_\epsilon(k)=\frac{\omega(k)-m}{\sqrt{\omega(k)-m+\epsilon}}.
\]
It is smooth with polynomially bounded derivatives and
$0\le w_\epsilon^2\le\omega-m$.
Its square tends monotonically to $\omega-m$ as
$\epsilon\downarrow0$. The family $g_{j,a}=w_\epsilon f_{j,a}$
need not be orthogonal, but
\[
 \sum_{j,a}|g_{j,a}\rangle\langle g_{j,a}|
    =w_\epsilon\Pi_R w_\epsilon\le w_\epsilon^2\le\omega-m
\]
as quadratic forms. All relevant smeared packets
$\omega^{\pm1/2}g_{j,a}$ are again translates of finitely
many Schwartz functions, so the cutoff and moment argument
above applies without alteration. Summing diagonal errors,
\[
 \Tr(\omega^{1/2}\gamma\omega^{1/2})
 \ge m\Tr\gamma+\sum_{j,a}\langle g_{j,a},\gamma g_{j,a}\rangle
 \ge m\Tr\gamma+N_R\sum_{a\le D_0}
       \langle f_a,w_\epsilon n w_\epsilon f_a\rangle
       +o(V_R^{\rm vol}).
\]
The inequality is an operator-form decomposition, so it
does not assume the particle projection commutes with
$\omega$ or with $n$. Combining with
\eqref{doubleparticles} and dividing by volume gives
\[
 \liminf \frac{\langle H\rangle}{V_R^{\rm vol}}
 \ge \sum_{a\le D_0}\big[2m\langle f_a,n f_a\rangle+
        \langle f_a,w_\epsilon n w_\epsilon f_a\rangle\big].
\]
Let $D_0\to\infty$ after $R\to\infty$. The cube-compressed
positive convolution operators have traces equal to the
diagonal of their kernels times the unit volume:
$\Tr(\mathbf1_C n\mathbf1_C)=n_\beta^{\rm dens}$ and
$\Tr(\mathbf1_C w_\epsilon n w_\epsilon\mathbf1_C)
=\int w_\epsilon^2 n\,\dd^dk/(2\pi)^d$.
For example these trace identities follow by factoring the
square roots of the nonnegative integrable Fourier multipliers
against the cube projection; their Hilbert--Schmidt squared
norm is exactly volume times the Fourier integral.
Finally let $\epsilon\downarrow0$ by monotone convergence.
The result is
$2m n_\beta^{\rm dens}+\int(\omega-m)n
=\rho_\beta+m n_\beta^{\rm dens}$.
Since any subsequence violating the desired bound would have
a uniform energy-density bound, this proves Theorem \ref{pure}
with the extended infimum convention.
The mixed Gaussian attaining state from Theorem \ref{thm:main}
has energy $\rho_\beta V_R^{\rm vol}+O(R^{d-1})$.
The new strictly positive density gap excludes all pure
Gaussian optima for large $R$. No claim about the optimal
unrestricted pure-state problem is required.

\section{Pure extensions: exact remote purification and sharp bulk energy}
\label{sec:remote}
A mixed minimizing covariance need not mean that purity itself is costly. We now show that the volume penalty of Theorem~\ref{pure} is sharp \emph{for Gaussian states}, whereas unrestricted pure states in the same Fock representation can approximate the mixed energy minimum within a constant. The distinction is the energy of the remote purification: a countable Schmidt label can be carried by a single excitation, but a Gaussian purification must pay for its symplectic occupations. No second physical field, sharp spatial tensor factor, or changed local constraint is used.

Let $E_{\rm p}(R)$ denote the infimum over all pure normal finite-energy states with the prescribed exact restriction, without a Gaussian assumption, and let $N=d\Gamma(I)$. Write $e(\rho)=\Tr\rho H$, $n(\rho)=\Tr\rho N$.

\begin{theorem}[Remote purification bounds and sharp Gaussian cost]\label{remotethm}
For each bounded diamond in the massive free field on all of $\R^d$, any normal finite-energy state $\rho$ has pure normal extensions of its \emph{exact same restriction} with energies arbitrarily close to or below $e(\rho)+m$. If $\rho$ is centered Gaussian, there are also centered pure normal Gaussian extensions of its exact restriction with energies arbitrarily close to or below $e(\rho)+m n(\rho)$. These bounds concern infima, not necessarily attained pure optima.

In particular in the thermal replication problem, both pure feasible sets are nonempty and
\[
 E(R)\le E_{\rm p}(R)\le E(R)+m,\qquad
 \lim_{R\to\infty}\frac{E_{\rm pg}(R)}{|B_R|}
 =\rho_\beta+m n_\beta^{\rm dens}\quad (d=1,3).
\]
For $d=3$ pure unrestricted preparation has the same signed surface excess up to $o(A_R)$ as mixed preparation, whether or not the latter has a limiting surface coefficient. In $d=1$ the difference is bounded by $m$ but this does not determine the surface constant.
\end{theorem}

\paragraph{Local ancillary CCR with asymptotically vacuum particle modes.}
We use real $L^2$ wave packets and their complexifications. Write $Q(f)=\phi(\omega^{1/2}f)$ and $P(f)=\pi(\omega^{-1/2}f)$ for vacuum particle quadratures, initially on their regular domains and by continuity for one-particle tests. Select countably many real normalized $f_j\in C_c^\infty(\R^d\setminus\overline B_R)$ with disjoint supports, by dilating a fixed smooth normalized bump to sufficiently large widths and placing each support sufficiently far away. They form an orthonormal family. For any prescribed small $\varepsilon>0$, the choices can be made with
\begin{align}
 \sum_j\big(&\|\omega^{1/2}f_j-\sqrt m f_j\|^2+
 \|(\omega-m)^{1/2}f_j\|^2 \notag\\
 &+\|\omega^{1/2}(u_j-f_j)\|^2+
 \|\omega^{1/2}(v_j-f_j)\|^2\big)<\varepsilon^2,\label{smallpack}\\
 u_j&=\sqrt m\,\omega^{-1/2}f_j,\qquad
 v_j=m^{-1/2}\omega^{1/2}f_j .
\end{align}
Indeed dilation makes each Fourier multiplier in these four norms tend to its value zero at momentum zero after subtraction; dominated convergence holds by Schwartz decay and positive mass. Choose the four-norm sum for bump $j$ less than $\varepsilon^2 2^{-j}$; translations do not change any norm. The exact duality $\langle v_i,u_j\rangle=\delta_{ij}$ follows from the Fourier multipliers. The associated physical quadratures are
\[
 Q(u_j)=\sqrt m\,\phi(f_j),\qquad P(v_j)=m^{-1/2}\pi(f_j).
\]
Both commute in Weyl form with the entire diamond algebra by the time-slice property and their disjoint Cauchy support. They are exactly canonical pairs, not approximately local vacuum particles.

Let $F,U,V$ be the column maps from $\ell^2$ with columns $f_j,u_j,v_j$, respectively; $\Pi=FF^*$, $Q_0=I-\Pi$. The symbols $U,V$ in this paragraph are one-particle column maps, not Fock unitaries or quadrature covariances. Define the real bounded operator
\[
 T=UF^*+(I-UV^*)Q_0,\qquad T-I=(U-F)F^*-U(V-F)^*Q_0 .
\]
Then $TF=U$, $T^*V=F$, since $V^*U=I_{\ell^2}$. By \eqref{smallpack}, both $U-F$ and $V-F$ have Hilbert--Schmidt norm $O_m(\varepsilon)$ including after left multiplication by $\omega^{1/2}$. Also $\|\omega^{1/2}F\|\le\sqrt m+\varepsilon$, so $\omega^{1/2}U,\omega^{1/2}V$ are bounded uniformly. In particular $\|T-I\|=O_m(\varepsilon)$ and $T$ is invertible for sufficiently small $\varepsilon$. Both $\omega^{1/2}(T-I)$ and $\omega^{1/2}(T^*-I)$ have Hilbert--Schmidt norm $O_m(\varepsilon)$, by the displayed formula and its adjoint (use $\omega^{1/2}Q_0(V-F)$ bounded in Hilbert--Schmidt norm by the sum of its two terms). The corresponding right-weighted statements follow by taking adjoints. The same estimates apply to $T^{-1}-I$ and $T^{-*}-I$: $\omega^{1/2}T\omega^{-1/2}=I+O_m(\varepsilon)$ on the form domain, as is the corresponding expression for $T^*$, so their inverses are uniformly bounded there; multiply the difference identities by these inverses. In particular $T^{-*}F=V$.

The transformation of test quadratures $(q,p)\mapsto(Tq,T^{-*}p)$ preserves the exact symplectic form. Its creation mixing part is Hilbert--Schmidt by the preceding estimates. Hence the Shale criterion for the ordinary vacuum Fock representation \cite{shale} provides a unitary $W$ with
\[
 W Q(f) W^*= Q(Tf),\qquad W P(f) W^*=P(T^{-*}f).
\]
These identities are equivalently identities of Weyl operators and do not require formal point fields. In particular $W$ maps the ordinary Fock mode factor on $\Pi\mathcal H$ to the remote CCR factor just described. Let $\mathcal M_R$ be the diamond algebra. Commutation with all those remote canonical quadratures gives the exact inclusion
\begin{equation}\label{incl}
 W^*\mathcal M_R W\ \subset\
 I_{\mathcal F(\Pi\mathcal H)}\otimes
 \mathcal B(\mathcal F(Q_0\mathcal H)).
\end{equation}
Here $\mathcal H=L^2(\R^d)$ is the vacuum one-particle space. The ordinary particle-mode Fock decomposition is exact even though there is no sharp spatial inside/outside Fock factor; the von Neumann algebra of the full orthonormal family of ordinary mode Weyls is the whole first factor.

\paragraph{Uniform energy control of the auxiliary change of modes.}
For either $W$ or $W^*$, the test-function coefficients in the annihilation transformation have the form $a(f)\mapsto a(Af)+a^\dagger(B\bar f)$ with $A-I$ and $B$ of size $O_m(\varepsilon)$ in Hilbert--Schmidt norm both unweighted and after left or right multiplication by $\omega^{1/2}$. For $W$ this follows from $A=(T+T^{-*})/2$, $B=(T-T^{-*})/2$ (the sign of $B$ depends on annihilation convention and is immaterial); for $W^*$ use the inverse. For a unit vector $\psi$ in the energy form domain, $\|a(g)\psi\|\le\|g\|\sqrt{\langle N\rangle_\psi}$ and $\|a^\dagger(g)\psi\|\le\|g\|\sqrt{\langle N\rangle_\psi+1}$. Using an orthonormal test basis whose span is a form core for $\omega^{1/2}$, the energy form is the sum $\sum_j\|a(\omega^{1/2}e_j)\psi\|^2$. First use the unweighted basis and the annihilation transformation to obtain preservation of the number form domain; then use the energy core and the triangle inequality in the square-summed Hilbert norm. For either direction the transformed energy square root is at most
\[
 \sqrt{e(\psi)}+
 \|(A-I)\omega^{1/2}\|_2\sqrt{n(\psi)}
 +\|B\omega^{1/2}\|_2\sqrt{n(\psi)+1}.
\]
The basis formula with the core also proves membership of the transformed state in the energy form domain when the sum is finite. Since $n(\psi)\le e(\psi)/m$, squaring and applying the same unweighted argument for number gives, for any normal finite-energy density operator $\rho$ by summing its spectral decomposition,
\begin{equation}\label{energyW}
 e(W^{\pm1}\rho W^{\mp1})\le(1+C_m\varepsilon)e(\rho)+C_m\varepsilon,\quad
 n(W^{\pm1}\rho W^{\mp1})\le(1+C_m\varepsilon)n(\rho)+C_m\varepsilon .
\end{equation}
This is the required quantitative form control, stronger than mere Shale implementability.

We also need comparison with the block-diagonal one-particle energy. From \eqref{smallpack}, the commutator $[\omega^{1/2},\Pi]$ equals $D F^*-F D^*$ with $D=\omega^{1/2}F-\sqrt m F$, hence has norm at most $2\varepsilon$. Thus $\|\omega^{1/2}Q_0\omega^{-1/2}\|\le1+2\varepsilon/\sqrt m$. Restrict the positive energy form to $Q_0\mathcal H$ and let $e_B$ denote its second-quantized expectation there. For a state $\widetilde\rho$ with complement marginal $\rho_B$,
\begin{equation}\label{Bcost}
 e_B(\rho_B)\le(1+2\varepsilon/\sqrt m)^2 e(\widetilde\rho),
 \qquad n_B(\rho_B)\le n(\widetilde\rho).
\end{equation}
The first bound follows directly by second quantization of the form inequality; the second by orthogonal mode decomposition. On the ancilla factor, $\Pi\omega\Pi\le(\sqrt m+\varepsilon)^2\Pi$ as a form. Finally the cross energy is uniformly small: for $f$ in the one-particle form domain,
\[
 |\langle\omega^{1/2}\Pi f,\omega^{1/2}Q_0 f\rangle|
 =|\langle(\omega-m)^{1/2}\Pi f,(\omega-m)^{1/2}Q_0 f\rangle|
 \le \frac{\varepsilon}{\sqrt m}
         \sqrt{e_A(f)e_B(f)},
\]
where $e_A(f)=\|\omega^{1/2}\Pi f\|^2$, $e_B(f)=\|\omega^{1/2}Q_0 f\|^2$. This uses $\|(\omega-m)^{1/2}F\|\le\varepsilon$ and orthogonality. Thus total energy is at most $(1+\varepsilon/\sqrt m)$ times the block energy, as a form and on Fock space. No uncontrolled cross correlations in a purification are discarded.

\paragraph{Unrestricted pure extension with a one-particle label.}
Set $\widetilde\rho=W^*\rho W$. Its complement marginal $\rho_B$ is normal on $\mathcal F(Q_0\mathcal H)$ and has finite energy by \eqref{energyW}--\eqref{Bcost}. Spectrally decompose $\rho_B=\sum_j p_j|\psi_j\rangle\langle\psi_j|$. Use a single ancillary particle to encode the whole countable label:
\[
 \Psi=\sum_j\sqrt{p_j}\,|1_{f_j}\rangle\otimes\psi_j.
\]
This is a normalized vector in the \emph{same} vacuum Fock space. Its complement marginal is exactly $\rho_B$, and the particle count on the ancilla is exactly one, even if the complement has infinite rank. Its block energies are $e_B(\rho_B)$ and at most $(\sqrt m+\varepsilon)^2$, respectively. Its real total energy obeys the preceding block comparison (indeed cross expectations vanish in a fixed ancilla count sector). Consequently $W\Psi$ represents exactly the original state on $\mathcal M_R$ by \eqref{incl}, and by \eqref{energyW} its energy is at most $e(\rho)+m+O_m(\varepsilon)(e(\rho)+1)$. Choose arbitrarily small $\varepsilon$ for each fixed state. This proves the first assertion of Theorem~\ref{remotethm}. The cost bound is an infimum inequality, not a claim of a pure minimizer or a bounded spatial preparation apparatus.

\paragraph{Normal Gaussian purification and its particle cost.}
Now let $\rho$ be centered Gaussian. Unitary $W$ is Bogoliubov and $\rho_B$ is also normal centered Gaussian with finite number and finite restricted energy. We detail why an infinite-mode Gaussian purification can be made with finite ancillary occupation not greater than $n_B(\rho_B)$.

Write $G$ for its real covariance in the vacuum convention $I/2$ and $J$ for the canonical real orthogonal complex structure on the complement. Then $G-I/2$ is Hilbert--Schmidt by finite particle trace and the covariance block positivity used in Lemma~\ref{purilemma}. The uncertainty inequality and boundedness imply $G$ is bounded below: for unit $f$, using $Jf$ in the real uncertainty inequality gives $\langle f,Gf\rangle\|G\|\ge1/4$. Let $K=G^{1/2}JG^{1/2}$ and $J'=K|K|^{-1}$. This is an orthogonal complex structure commuting with $|K|$; $|K|$ is positive invertible and $|K|-I/2$ is compact and Hilbert--Schmidt. The latter follows from $G-I/2$ via the square-root difference formula on positive bounded-below operators (or the Sylvester equation for their square-root difference). Choose a real orthogonal $O$ with $O^*J'O=J$, and put $D_0=O^*|K|O$. Then $D_0$ commutes with $J$, and $S=G^{1/2}O D_0^{-1/2}$ obeys $S^*JS=J$, $G=S D_0 S^*$. Uncertainty implies $D_0\ge I/2$ by this symplectic congruence. It is diagonal in a complex orthonormal basis with eigenvalues $\nu_j\ge1/2$, including the possible vacuum subspace. Since $|K|^{-1}-2I$ and $G-I/2$ are Hilbert--Schmidt, $SS^*-I$ is Hilbert--Schmidt. The polar decomposition of the symplectic $S$ has orthogonal symplectic factor and positive symplectic factor $(SS^*)^{1/2}$ differing from identity by a Hilbert--Schmidt operator. Its creation mixing part is therefore Hilbert--Schmidt; the diagonalization is implementable by Shale on the complement.

As in Lemma~\ref{purilemma}, compress $G$ to finite complex-mode spaces and extend by vacuum. The compact covariance difference gives norm convergence, hence convergence of isolated symplectic eigenvalues above $1/2$. For every finite compression the trace-norm inequality $2\sum\nu_{j,l}\le\Tr_{\rm real}G_l$ gives total excess at most its actual particle expectation, bounded by $n_B(\rho_B)$. Every finite partial sum of nonzero excess eigenvalues in the full covariance has that same bound by spectral convergence. Increasing the partial sum proves $\sum_j(\nu_j-1/2)\le n_B(\rho_B)$. No trace-class assertion about $G-I/2$ is needed.

For each diagonal mode with occupation $\nu_j-1/2$, the standard two-mode squeezed vacuum on that mode and an ancillary $f_j$ has precisely that thermal diagonal marginal and the same partner occupation. Their direct product is a normal pure Gaussian: its creation mixing is square summable since the sum of occupations is finite, so the direct-sum squeezes satisfy Shale. Vacuum modes require no partner excitation. Apply the implementing symplectic congruence on the complement only to obtain exactly $G$. This transformation preserves the ancilla marginal, and the resulting complement has the specified finite restricted energy. Thus the purified vector has block energy at most $e_B(\rho_B)+(\sqrt m+\varepsilon)^2 n_B(\rho_B)$; the cross energy comparison and \eqref{energyW} show it is in the full energy domain. Acting with $W$ yields a pure centered Gaussian vector in the original Fock representation with the exact local restriction and energy at most
\[
 e(\rho)+m n(\rho)+O_m(\varepsilon)(e(\rho)+1).
\]
This proves the second assertion of Theorem~\ref{remotethm}. Only available outside space and a physical mass gap were used.

\paragraph{Matching the thermal bulk penalty.}
For each $R$ use a centered Gaussian coherent mixture constructed by multiplying the thermal excess classical fields $\phi_T,\pi_T$ by a real smooth cutoff $\chi_R$, equal to one on $B_R$, supported in $B_{R+1}$, and with uniformly bounded gradient. They are independent with stationary covariances $D_\phi,D_\pi$ of Section 1. The resulting finite-energy coherent mixture is exactly locally thermal. Stationarity, the smooth thermal spectra and $\mathbb E[\phi_T\nabla\phi_T]=0$ give its energy
\[
 e(\rho_R)=\rho_\beta\|\chi_R\|_2^2+
 \tfrac12 C_\phi(0)\|\nabla\chi_R\|_2^2
 =\rho_\beta|B_R|+O(A_R).
\]
Its particle number is half the sum of the expectations of $\|\omega^{1/2}\chi_R\phi_T\|^2$ and $\|\omega^{-1/2}\chi_R\pi_T\|^2$. For example the first is, in the prescribed Fourier measure,
\[
 \int\frac{\dd^dk\,\dd^dq}{(2\pi)^{2d}}\,
 |\hat\chi_R(k-q)|^2\,\omega(k)\frac{n(q)}{\omega(q)}.
\]
The second has multiplier $\omega(k)^{-1}$ and spectral factor $\omega(q)n(q)$. Both multipliers are uniformly Lipschitz at fixed $m>0$. Replacing them by their values at $q$ incurs error bounded by a fixed constant times $\int |p|\,|\hat\chi_R(p)|^2\dd^dp/(2\pi)^d\le \|\chi_R\|_2\|\nabla\chi_R\|_2=o(|B_R|)$. Therefore $n(\rho_R)=n_\beta^{\rm dens}|B_R|+o(|B_R|)$. The Gaussian purification upper bound, with arbitrarily small $\varepsilon$ at each $R$, gives the matching limsup for Theorem~\ref{pure}. The unrestricted pure inequality follows by taking $\rho$ to be the mixed unrestricted minimizer, or any minimizing sequence. This completes Theorem~\ref{remotethm}.

The volume penalty is thus a restriction to Gaussian correlations, not a general cost of quantum purity. Both upper constructions make use of an arbitrarily large remote region with arbitrarily low momentum spread, in an unbounded spatial universe. They do not provide a bounded-volume, local-time or work-constrained preparation protocol. This argument does not take a massless limit (Section~\ref{sec:massless} treats that separate problem), nor determine the sharp massive pure-versus-mixed \emph{constant} cost.

\section{Gapless space: purity has no energy price in the infimum}
\label{sec:massless}
We now change the field to the massless real free scalar on $\R^d$ with $d\ge3$, in its usual vacuum Fock representation $\mathcal H=L^2(\R^d)$, $h=(-\Delta)^{1/2}$, $H_0=d\Gamma(h)$. No zero mode is added. The positive operator $h$ has trivial kernel but no positive lower bound, so $H_0$ need not control the expected number. In particular the preceding massive proof cannot be specialized by substituting $m=0$. We construct soft but narrow-band ancillary CCR, rather than merely wide packets at zero momentum.

\begin{theorem}[Gapless exact purification]\label{gapless}
Fix a bounded double cone. For every normal state $\rho$ of finite $E=\Tr \rho H_0$, and every $\epsilon>0$, a normalized pure vector in the same Fock space has exactly the same state on the double-cone algebra and energy at most $E+\epsilon$. No finite expected particle number is required. If $\rho$ is normal centered Gaussian, the pure extension can be chosen centered Gaussian.

In particular, for any prescribed local state admitting a normal finite-energy extension, the unrestricted pure and mixed energy infima coincide at each fixed region. If the local state is centered and admits a normal finite-energy Gaussian extension, its pure and mixed Gaussian energy infima likewise coincide (independently of the unrestricted infimum). For the ordinary massless thermal local state at any fixed positive inverse temperature in $d\ge3$ both feasible classes are nonempty. This purification theorem alone makes no assertion of attainment or equality of the Gaussian and unrestricted infima; Theorem~\ref{ir:theorem} addresses those questions for the thermal target.
\end{theorem}

\paragraph{The soft, narrow-band exterior packets.}
Fix a small target frequency $\lambda>0$ and accuracy $\delta>0$. Write $D=h/\lambda$ and select countably many disjoint real normalized smooth compactly supported packets $f_j$ wholly exterior at time zero, such that
\begin{equation}\label{softpack}
 \sum_j\sum_{s\in\{-1,-1/2,1/2,1\}}\|(D^s-I)f_j\|^2<\delta^2.
\end{equation}
Here negative powers use their actual spectral domains. To construct them, take a real smooth nonzero compactly supported bump $\chi$, set $\chi_L(x)=L^{-d/2}\chi(x/L)$, and use the normalized derivative $\partial_{x_1}(\chi_L(x)\cos(\lambda x_1))$. The Fourier transform consists of two translates of $\hat\chi_L$ centered at $\pm\lambda e_1$, times $i k_1$. Its norm tends to $\lambda\|\chi\|/\sqrt2$ (the cross integral vanishes as the two peaks separate). For each power in \eqref{softpack} the multiplier on the unnormalized shifted peak is $i k_1[(|k|/\lambda)^s-1]$. At each fixed rescaled momentum $k=\pm\lambda e_1+u/L$ it tends to zero. For $s=-1$, $|k_1|/|k|\le1$ removes the apparent singularity; for $s=-1/2$ the product is bounded by a constant times $1+|k|$, and the positive powers have polynomial bounds. Thus Schwartz decay and dominated convergence establish the four estimates. For fixed $\lambda$ the widths can be chosen one by one to make the sum smaller than $\delta^2$, then each packet is translated far enough to make supports disjoint and exterior. Translation preserves all norms. Constants in the later operator estimates depend only on these scaled errors, not the widths or translations. The derivative also ensures the necessary inverse power domain without excising momentum zero by a nonlocal projection.

Use the same column notation as in Section~\ref{sec:remote}: $F e_j=f_j$, $U=D^{-1/2}F$, $V=D^{1/2}F$, $\Pi=FF^*$, $Q_0=I-\Pi$ and $T=UF^*+(I-UV^*)Q_0$. The column identities $V^*U=I$, $TF=U$, $T^*V=F$ are exact. Define $Q(f)=\phi(h^{1/2}f)$ and $P(f)=\pi(h^{-1/2}f)$ as vacuum particle quadratures (equivalently the Weyl quadratures extended to one-particle tests). Then $Q(U e_j)=\sqrt\lambda\,\phi(f_j)$ and $P(V e_j)=\lambda^{-1/2}\pi(f_j)$ are genuine local Cauchy smearings, with their usual equal-time CCR and disjointness from the specified double cone. Momentum wave packets alone do not assert locality.

\paragraph{Two-sided infrared and energy-weighted control.}
Here are explicit weighted estimates in place of the massive number argument. For $B=F,U,V$ put $B_\pm=D^{\pm1/2}B$. All differences $B-F,B_\pm-F$ are Hilbert--Schmidt of norm $O(\delta)$ by \eqref{softpack}. Each column map and its indicated weighted variants are bounded on $\ell^2$. They agree with the corresponding closed operators on all of $\ell^2$ by approximating with finite column sums and using closedness of $D^{\pm1/2}$. Factor
\[
 D^{\pm1/2}\Pi D^{\mp1/2}=F_\pm F_\mp^*
 =\Pi+O(\delta),\qquad
 D^{\pm1/2}Q_0 D^{\mp1/2}=I-F_\pm F_\mp^* .
\]
These identities hold on the relevant spectral domain and extend boundedly; $\Pi$ maps into both weighted domains and $Q_0$ preserves each. Let $S_0=T-I=(U-F)F^*-U(V-F)^*Q_0$. The factorization gives for each sign
\[
 D^{\pm1/2}S_0 D^{\mp1/2}
 =(U_\pm-F_\pm) F_\mp^*
   - U_\pm(V_\mp-F_\mp)^*(I-F_\pm F_\mp^*)=O(\delta)
\]
in operator norm. For the adjoint use the opposite sign and take the adjoint; equivalently use $S_0^*=F(U-F)^*-Q_0(V-F)U^*$. The same formulas show that $S_0,S_0^*$ are Hilbert--Schmidt unweighted and after left multiplication by either $D^{1/2}$ or $D^{-1/2}$, with norm $O(\delta)$, since each term contains a small Hilbert--Schmidt difference. Right-weighted variants extend by adjunction. These statements can first be checked on spectral cutoffs; for example $D^{\mp1/2}z$ lies in the domain of $D^{\pm1/2}$ there, and the column maps preserve that domain. More directly $S_0,S_0^*$ themselves map all of $\mathcal H$ into both weighted domains by the column formulas. The extended conjugations give $\|D^{s} S_0 x\|\le C\delta\|D^s x\|$ on each domain, $s=\pm1/2$.

Choose $\delta$ sufficiently small. $T^{-1},T^{-*}$ are obtained by Neumann inversion; the series converge on each weighted domain in its graph norm, using both the ordinary and the homogeneous weighted bounds on $S_0,S_0^*$. Hence the weighted conjugations of the inverses are the inverses of the corresponding bounded conjugations. Using $T^{-1}-I=-T^{-1}S_0$ and its adjoint also gives the Hilbert--Schmidt bounds with weights for the inverse differences. There is no uncontrolled inversion of $h$ near zero. In particular the symplectic test map $(T,T^{-*})$ has Hilbert--Schmidt creation mixing and Shale supplies a unitary $W$ on the same Fock space. For both $W$ and $W^*$ their annihilation transformation coefficients $A-I,B$ obey
\begin{align}
 \|h^{-1/2}(A-I)h^{1/2}\|+\|h^{-1/2}B h^{1/2}\|&\le C\delta,\label{relsoft}\\
 \|(A-I)h^{1/2}\|_2+\|B h^{1/2}\|_2&\le C\sqrt\lambda\,\delta. \label{hssoft}
\end{align}
Here $A,B$ are formed from the corresponding direct and inverse-adjoint maps as in Section~\ref{sec:remote}. All maps are real, so complex conjugation commutes with $h$. The ordinary Hilbert--Schmidt mixing is $O(\delta)$ as well. All constants are independent of $\lambda$.

\paragraph{Implementing the change on the whole energy form domain.}
For any vector $\psi$ with finite $E(\psi)$ (not assumed in the number form domain), the map $f\mapsto a(h^{1/2}f)\psi$, initially on spectral cutoffs, extends anti-linearly to a Hilbert--Schmidt operator from $\mathcal H$ to Fock space with squared norm $E(\psi)$. This follows by Parseval in each symmetric particle sector and summing the positive terms; explicitly the annihilation integral is the energy form of the second quantization. For $g\in\operatorname{Dom}(h^{-1/2})$ one obtains the bound $\|a(g)\psi\|\le \|h^{-1/2}g\|\sqrt{E(\psi)}$. The usual creation formula gives $\|a^\dagger(g)\psi\|^2=\|a(g)\psi\|^2+\|g\|^2\|\psi\|^2$. Both identities follow sectorwise and extend by closure; they do not invoke $N$.

Choose a real orthonormal basis $(e_j)$ in an energy form core for $h$ (with span a core for $h^{1/2}$). Put $g_j=h^{1/2}e_j$, so $h^{-1/2}g_j=e_j$. The weighted-domain bounds prove that all transformed tests $A g_j$, $B\bar g_j$, and the corresponding real quadrature tests lie in $\operatorname{Dom}(h^{-1/2})$. On the energy-form domain the two Weyl-generator identities therefore give the corresponding annihilation identity for $W^{\pm1}\psi$ at each $g_j$: the two self-adjoint one-mode quadratures have the same common domain as $a(g_j),a^\dagger(g_j)$ (by the oscillator number basis and the complementary Fock factor). This argument justifies the unbounded-operator identities before assuming finite number of the transformed vector.

For the linear difference term, compose the Hilbert--Schmidt annihilation map with the bounded operator $h^{-1/2}(A-I)h^{1/2}$. For the creation term do the same with $h^{-1/2}Bh^{1/2}$, then add the vacuum contribution $\|Bh^{1/2}\|_2^2\|\psi\|^2$. By \eqref{relsoft}--\eqref{hssoft} and the triangle inequality in the direct sum over $j$,
\begin{equation}\label{softenergy}
 \sqrt{E(W^{\pm1}\psi)}\le
 (1+C\delta)\sqrt{E(\psi)}+C\sqrt\lambda\,\delta\,\|\psi\|.
\end{equation}
The finite-basis sums are nonnegative; the core basis and sectorwise Parseval establish that their finite limit indeed implies membership in the energy form domain. In particular if the sum is finite for a vector, its one-sector energy forms are finite by the adjoint of $h^{1/2}$ restricted to the core, and their positive sum is finite. This also proves the estimate for all density operators by spectral decomposition and the triangle inequality over that decomposition. For example, let the density operator mix the $2^j$-particle vectors in normalized modes of mean frequency at most $2^{-j}$, with probabilities $2^{-j}$ for $j\ge1$. Its mean energy is at most one, while its mean number is infinite; the theorem genuinely includes such states. It yields $E(W^{\pm1}\rho W^{\mp1})\le(1+C'\delta)E(\rho)+C'\lambda\delta$ for normalized states. We used the energy-relative conjugations rather than the false inequality $N\lesssim H_0$. General unbounded quadratic Hamiltonian diagonalization and implementability have been studied in \cite{namgapless}; here the relative estimates control a different, local exact purification problem. The unweighted Hilbert--Schmidt estimate similarly preserves finite number whenever it is available, with $N(W^{\pm1}\rho W^{\mp1})\le (1+C'\delta)N(\rho)+C'\delta$.

\paragraph{Exact pure extension.}
By the exterior support of the transformed CCR the exact inclusion \eqref{incl} holds in the massless theory. Set $\widetilde\rho=W^*\rho W$, and trace the ordinary mode factor $\mathcal F(\Pi\mathcal H)$ to obtain $\rho_B$ on the complement. As quadratic forms
\[
 Q_0 h Q_0\le (1+C\delta)^2 h,\qquad
 \Pi h\Pi\le \lambda(1+\delta)^2\Pi.
\]
The first follows from the norm of $h^{1/2}Q_0 h^{-1/2}$, the second from the bound on $F_+$. Thus the complement has finite restricted energy even if expected number is infinite. Purify its exact spectral density matrix by the single-particle label $\Psi=\sum_j\sqrt{p_j}|1_{f_j}\rangle\otimes\psi_j$ as before. Every component has exactly one particle on the ancilla. To see cross-energy cancellation at the form level, use the ordinary mode split of every annihilation test: $a(\Pi g_j)\Psi$ lies in the zero-ancilla-number subspace, whereas $a(Q_0 g_j)\Psi$ lies in the one-ancilla-number subspace. The two summed squares are exactly the block energies, finite by the displayed bounds and the two reduced states. Therefore $E(\Psi)\le E_B(\rho_B)+\lambda(1+\delta)^2$ without requiring a finite total number. Transform back with $W$ and apply \eqref{softenergy}, yielding
\[
 E(W\Psi)\le(1+C''\delta)E(\rho)+C''\lambda .
\]
Its restriction is exactly that of $\rho$ by the inclusion; no approximate equality or weak limit of the local state is used. First take $\delta$ sufficiently small for the given finite $E$, then $\lambda$ arbitrarily small, to obtain the required $\epsilon$.

\paragraph{Gaussian purification without a number hypothesis.}
We record why normal Gaussian density operators in the usual vacuum Fock representation in fact have finite expected number, regardless of the energy operator. This is consistent with the known infinite-mode covariance characterization \cite{bhatgauss}. Here is a direct argument. Continuity of the Weyl characteristic of a normal state at zero implies a bounded covariance $G$ (and continuous real linear mean, removable by a Fock displacement). For a centered Gaussian finite-mode compression with $D_0$ complex modes, write $a_i,b_i$ for eigenvalues of its real covariance paired in increasing and decreasing order. The real block version of the uncertainty inequality, via its Schur complement, gives $G\ge J G^{-1}J^*/4$, so $a_i b_i\ge1/4$ and $a_i+b_i\ge1$. All eigenvalues are bounded by one fixed $M$ from the full covariance. Hence
\[
 (a_i+1/2)(b_i+1/2)\ge1+(a_i+b_i-1)/2.
\]
Using $\log(1+x)\ge x/(1+x)$ yields $\log\det(G+I/2)\ge [\Tr_{\rm real}G-D_0]/[2(1+M)]$. The centered finite-mode vacuum probability equals $\det(G+I/2)^{-1/2}$ (the Weyl overlap integral with the vacuum Gaussian). For a normal Fock density operator the projection onto no excitations in the tail of any complete complex orthonormal basis converges strongly to the identity as the starting index tends to infinity. Choose a tail with vacuum probability at least $1/2$; every finite subset of it also has vacuum probability at least $1/2$. The determinant estimate bounds the sum of expected particle occupations of every such finite subset by $2(1+M)\log 2$ uniformly. The finite initial modes have finite occupation because their covariance is finite. This proves finite total expected number. Any displacement contributes its squared one-particle norm, finite by continuity of the linear mean, so the conclusion also holds with means.

For Gaussian $\rho$, $W^*\rho W$ and $\rho_B$ are centered normal Gaussian for centered input. Number remains finite (unweighted Bogoliubov bound or preceding fact). Use the Gaussian purification on partner modes proved in Section~\ref{sec:remote}; the ancillary occupation is bounded by $N_B(\rho_B)\le(1+C\delta)N(\rho)+C\delta$. Its energy is thus at most $\lambda(1+\delta)^2$ times this occupation. Cross energy need not vanish as particle count on the ancilla is not fixed. Instead set $C_\Pi=h^{1/2}\Pi h^{-1/2}=\Pi+O(\delta)$. For $u=h^{1/2}\Pi f$, $v=h^{1/2}Q_0f$ one has $C_\Pi u=u$, $C_\Pi v=0$. It follows that $\|(I-\Pi)u\|\le C\delta\|u\|$, $\|\Pi v\|\le C\delta\|v\|$, hence $|\langle u,v\rangle|\le2C\delta\|u\|\|v\|$. Total energy is bounded as a quadratic form by $(1+2C\delta)$ times the block-diagonal energy; the common form domain follows since each projection preserves $\operatorname{Dom}(h^{1/2})$. The second-quantized inequality shows that the Gaussian purification has finite actual energy, not merely formal marginal energies. Transform back with $W$ to obtain an exact centered pure Gaussian extension of energy bounded above by $(1+C'''\delta)E(\rho)+C'''\lambda(N(\rho)+1)$ for sufficiently small $\delta$. Choose arbitrarily small $\delta,\lambda$ for the given normal Gaussian input. A local centered constraint is not changed by removing any global displacement of a feasible Gaussian state: finite energy bounds its coherent energy and its local mean vanishes. Together these arguments prove the two separate equalities of infima in Theorem~\ref{gapless}.

\paragraph{Exact massless thermal feasibility.}
For fixed $\beta>0$ in spatial dimension $d\ge3$, the thermal excess time-zero spectra are $h^{-1}n_\beta(h)$ and $h n_\beta(h)$, $n_\beta(k)=(e^{\beta k}-1)^{-1}$. The first behaves as $O(|k|^{-2})$ at zero, locally integrable for $d>2$, and both decay exponentially at infinity. Take independent real centered stationary Gaussian fields with these covariances; all nonnegative spectral derivative moments needed here are finite. Multiply them by a smooth bounded-support cutoff $\chi$ equal to one on the diamond base. The field shift has finite expected $H^1$ norm and the momentum shift finite expected $L^2$ norm by the covariance and compact support. In the coherent one-particle amplitude the field contribution uses $h^{1/2}$ (finite by interpolation) and the momentum contribution $h^{-1/2}$: its low-momentum squared norm is bounded by the squared $L^1$ norm of the compactly supported shift times $\int_{|k|<1}|k|^{-1}\dd^dk$, finite for $d>1$; high momenta are controlled by $L^2$. Thus the random coherent displacement is defined in vacuum Fock with finite mean particle number. Its mean energy is half the expected integral of squared field gradient and squared momentum, finite. The coherent Weyl characteristic is the product of the vacuum Gaussian and the characteristic of the classical shifts; since $\chi=1$ on the relevant Cauchy tests, adding the two excess covariances gives exactly the massless KMS local characteristic. The time-slice property extends this equality to the whole diamond. This provides a normal centered Gaussian feasible state, so both infimum equalities refer here to finite, nonempty problems.

The gapless statement is not a continuity assertion as the massive model tends to zero mass. It rests on the extra narrow-band infrared construction, simultaneous positive and negative spectral-power estimates, and exact exterior locality. The outside purification can require arbitrarily large support; no constrained apparatus, finite preparation time, interacting gapless theory, or full one-dimensional massless scalar zero-mode result is inferred.

\section{Massless covariance reduction and infrared attainment}
\label{ir:sec}

We retain the massless model of Section~\ref{sec:massless}:
$\mathcal H=L^2(\R^d)$, $h=(-\Delta)^{1/2}$,
$H_0=d\Gamma(h)$, spatial dimension $d\ge3$, fixed $\beta>0$,
and the diamond $|t|+|x|<R$ with time-zero base $B_R$.
There is no additional zero mode. In contrast to the positive-mass
proof of Theorem~\ref{thm:main}, finite energy does not imply finite
expected particle number. Theorem~\ref{gapless} equates the pure and mixed
infima within each of two classes, but its proof does not identify the
unrestricted and Gaussian infima. We now identify them for this thermal
constraint and establish normal attainment in higher spatial dimension.

Let $E_*$ be the infimum of $\Tr(\rho H_0)$ over all normal
finite-energy states with the exact centered thermal restriction, and
let $E_G$ be the corresponding infimum over centered normal quasifree
states. Here and below a normal state is a density operator in the
original vacuum Fock representation. We define $E_{\rm rel}$ below
using energy-weighted covariance forms, not a relaxation to states on
the global von Neumann algebra.

\begin{theorem}[Massless covariance reduction and attainment]
\label{ir:theorem}
For every $d\ge3$ and fixed $R,\beta>0$ in the model just
specified, the weighted covariance problem has a minimizer and
\begin{equation}\label{ir:equality}
 E_{\rm rel}=E_*=E_G<\infty .
\end{equation}
For every minimizing weighted covariance $(\Gamma,\alpha)$, with
$\Tr\Gamma=E_{\rm rel}$, there are constants $C,\lambda_0>0$
independent of the minimizer such that
\begin{equation}\label{ir:tail}
 \Tr\bigl(1_{(0,\lambda]}(h)\Gamma\bigr)
 \le C(E_{\rm rel}+1)\lambda^{d-2},
 \qquad 0<\lambda\le\lambda_0.
\end{equation}
For $d\ge4$, each such covariance has finite unweighted particle trace
and is realized by a centered normal quasifree state with the required
local restriction and energy $E_*$. In particular the unrestricted
normal minimum is attained. For $d=3$, \eqref{ir:equality} and the
relaxed attainment hold, but normal attainment remains open.
\end{theorem}

Constants in this section may depend on the fixed region, dimension
and spatial cutoff; small spectral cutoffs are measured in fixed
units. The construction deletes the entire soft spectral band after
an exact exteriorization of its canonical modes. This is distinct from
the narrow-band ancillary modes for purification in
Section~\ref{sec:massless}.

\subsection{Weighted covariance forms and compactness}
\label{ir:relaxation}

Write $J$ for position-space complex conjugation (in the Fourier
representation $Jf(k)=\overline{f(-k)}$). All geometric cutoff and
canonical operators used below commute with $J$; a state's
covariance need not have that symmetry. Use real tests, extended by
complexification, and set
\[
 \mathcal V=\operatorname{Dom}(h^{1/2}),\qquad
 \mathcal D=\operatorname{Dom}(h^{-1/2})=h^{1/2}\mathcal V .
\]
The equality follows from the spectral inverses and the trivial kernel
of $h$. Both spaces are dense and $J$-invariant. In the particle
quadratures of Section~\ref{sec:massless},
$Q(f)=\phi(h^{1/2}f)$, $P(g)=\pi(h^{-1/2}g)$,
the vacuum covariance is $I/2$ and $[Q(f),P(g)]=i\langle f,g\rangle$
for real tests. The annihilator is
$a(f)=(Q(f)+iP(f))/\sqrt2$ for real $f$, with the usual
antilinear extension. Write $b(x)=a(h^{1/2}x)$ for $x\in\mathcal V$.

Here are the domain facts used throughout. For a vector $\psi$ in the
energy form domain, the antilinear map $x\mapsto b(x)\psi$ has a
Hilbert--Schmidt extension from $\mathcal H$ to Fock space with squared
Hilbert--Schmidt norm $\langle\psi,H_0\psi\rangle$. In each
$n$-particle sector, apply $h^{1/2}$ in one variable, contract that
variable with $x$, and multiply by $\sqrt n$. Parseval in that
variable and summation over sectors give exactly the positive
second-quantized form. Conversely, if the annihilation norms have a
finite squared sum in a real orthonormal basis with span a form core
for $h$, the same sectorwise identity yields membership in the energy
form domain and that value of the energy. Indeed, in each sector
the contraction functional on the span of the basis extends by its
square-summable coefficients; self-adjointness of $h^{1/2}$ and core
density identify the corresponding weak application of $h^{1/2}$
with its closed operator. Positive summation over sectors then gives
the full energy. Such a basis is obtained by using real orthonormal
bases in spectral annuli of ratio at most two, whose union is a
graph core for $h^{1/2}$. Also
\[
 \|b^\dagger(x)\psi\|^2=\|b(x)\psi\|^2+
                  \|h^{1/2}x\|^2\|\psi\|^2 .
\]
This is the one-mode creation identity; it follows by the
one-mode particle-number decomposition, without assuming finite
total number. For a density use its spectral decomposition and the
direct sum of these annihilation maps weighted by square roots of
the eigenvalues. The positive sum has squared norm $\Tr(\rho H_0)$
for a finite-energy density.

A feasible density can first be averaged with its image under Fock
parity. The thermal marginal is parity invariant, so the prescribed
local state and the energy are unchanged, and means of all
$\mathcal D$-test quadratures vanish. Its weighted particle form
$\Gamma[x]=\langle b^\dagger(x)b(x)\rangle$ extends to a positive
trace-class operator $\Gamma$ on $\mathcal H$, with
$\Tr\Gamma=\Tr(\rho H_0)$. In terms of an unweighted particle form
this is $h^{1/2}\gamma h^{1/2}$. We use $\Gamma$ for this weighted
operator within this section and $\rho$ for a Fock density.
On real $x,y\in\mathcal V$ let $\alpha(x,y)$ denote the pairing
$\langle b(x)b(y)\rangle$, interpreted as a pairing of creation and
annihilation vectors, not as a claim of a domain for their product.
Use its complex bilinear extension from real arguments.
The CCR give symmetry of $\alpha$ and the reverse normal moment
from the normal moment plus the vacuum form
$\langle h^{1/2}x,h^{1/2}y\rangle$ (with transposition for reverse
order). Positivity of $\langle L^\dagger L\rangle$ for any
finite complex linear combination $L$ of $b(x),b^\dagger(x)$ on
real tests is the full CCR covariance positivity. In particular,
Cauchy--Schwarz, with either test on the annihilation side, gives
\begin{align}
 |\alpha(x,y)|^2
 &\le \Gamma[x]\bigl(\Gamma[y]+\|h^{1/2}y\|^2\bigr),\notag\\
 |\alpha(x,y)|^2
 &\le \Gamma[y]\bigl(\Gamma[x]+\|h^{1/2}x\|^2\bigr).
 \label{ir:cs}
\end{align}
These inequalities are stated on real tests; the full complex
positivity includes the corresponding conjugations. Neither
$\Gamma$ nor $\alpha$ is required to be real.

Define the relaxed feasible set to consist of positive trace-class
$\Gamma$ and symmetric bilinear forms $\alpha$ on $\mathcal V$,
with the full CCR positivity just described and with the centered
real symmetrized covariance equal to the thermal covariance on
every local Cauchy test. Its objective is $\Tr\Gamma$; denote the infimum of this objective
by $E_{
m rel}$.
Explicitly, for real $a,b\in C_c^\infty(B_R)$ the local observable
$\phi(a)+\pi(b)$ is
$Q(h^{-1/2}a)+P(h^{1/2}b)$; the weighted arguments in $\mathcal V$
are $h^{-1}a,b$. The most singular squared norm at the origin is
controlled by $\int_{|k|<1}|k|^{-2}\,\dd^dk$, finite for $d>2$.
The prescribed covariance adds the thermal excess multipliers
$h^{-1}n_\beta(h)$ and $h n_\beta(h)$ to the vacuum field and
momentum covariances, with zero mixed excess. Equality of
variances for all these tests, including their real linear
combinations, is the constraint.

For completeness, the positivity condition is precisely the
uncertainty condition on the real symmetrized quadrature forms:
rewrite complex linear combinations of the quadratures as
linear combinations of $b,b^\dagger$ and use the reverse moment
fixed by the CCR. Hence the centered Gaussian characteristic,
with exponent minus one half the variance, defines a quasifree
state on the Weyl algebra of $\mathcal D\oplus\mathcal D$.
One can check Weyl positivity on every finite real span, extending
it to a finite nondegenerate symplectic span in that test space
if needed, and then use consistency. At this step it is only a
test-space state; it has not been represented by a global Fock
density. For a normal feasible input the exact Gaussian local
spectral laws fix the means and second moments, so the parity
average gives a relaxed feasible covariance at unchanged energy.
Thus
\begin{equation}\label{ir:order}
 E_{\rm rel}\le E_*\le E_G.
\end{equation}

All these variational problems have finite feasible values.
Indeed the construction at the end of Section~\ref{sec:massless}
takes independent thermal-excess Gaussian fields and multiplies
them by a compact smooth cutoff equal to one on the diamond base.
The excess field spectrum is $O(|k|^{-2})$ at zero and the ultraviolet
tails decay exponentially. The cutoff field has finite expected
$H^1$ norm and momentum finite expected $L^2$ norm. The field
Fock norm with $h^{1/2}$ is controlled by interpolation; the
momentum norm with $h^{-1/2}$ is controlled at low momentum by its
compact-support $L^1$ norm and the integrability of $|k|^{-1}$,
and at high momentum by its $L^2$ norm. The random displacement
therefore has finite expected particle norm and energy and defines
a normal centered Gaussian coherent mixture. Its local Weyl
characteristic is the vacuum characteristic times that of the
thermal excess shifts, hence precisely the thermal one.
In particular the target local restriction is normal in
the vacuum representation.

To minimize the relaxed problem, take a sequence with
$\Tr\Gamma_n\le M$. Since $0\le\Gamma_n\le M I$, a diagonal
subsequence on a countable dense set gives weak-operator
convergence to $\Gamma\ge0$. Finite orthonormal diagonal sums show
$\Tr\Gamma\le\liminf_n\Tr\Gamma_n$, taking the subsequence of
energies tending to the infimum. The inequalities \eqref{ir:cs}
give a uniform bound for the bilinear forms $\alpha_n$ on the
separable Hilbert graph space $\mathcal V$, with norm
$(\|x\|^2+\|h^{1/2}x\|^2)^{1/2}$ (use real and imaginary
parts for complex tests). Diagonal extraction on a countable
graph-dense set followed by this bound gives convergence on
each fixed pair in $\mathcal V$. All finite CCR positivity
inequalities and all fixed local covariance constraints survive.
The limit is a minimizer. This extraction is in weighted forms,
not a compactness assertion about normal states in infinite volume.

\subsection{Exteriorizing the entire soft band}
\label{ir:exterior}

Fix a real $\chi\in C_c^\infty(\R^d)$ equal to one on a
neighborhood of $\overline{B_R}$ and put
\[
 p=1_{(0,\lambda]}(h),\qquad q=I-p,\qquad
 \delta=\lambda^{(d-2)/2},\qquad 0<\lambda\le1 .
\]
The symbols $p,q$ here denote spectral projections, not the
momentum quadrature $P$. They commute with $h$ and $J$.
Set
\begin{equation}\label{ir:uv}
 U=p+u,\quad u=-h^{-1/2}\chi h^{1/2}p,\qquad
 V_0=p+v,\quad v=-h^{1/2}\chi h^{-1/2}p .
\end{equation}
We first justify the weighted products and their domains.

\paragraph{Simultaneous weighted ideal estimates.}
For a perturbation $X$ write $K(X)=h^{-1/2}Xh^{1/2}$,
initially on spectral annuli. The norm denoted by $\|X\|_{\mathcal I}$
will be the sum of
\[
 \|X\|_2,\quad \|K(X)\|,\quad
 \|h^{1/2}K(X)\|_2,\quad \|h^{1/2}K(X)^*\|_2
\]
and the same four norms with $X$ replaced by $X^*$.
The subscript $2$ denotes Hilbert--Schmidt norm. The domain
identities below are part of the class considered. In particular
$K(X^*)$ must not be identified with $K(X)^*$.

For $C(a,b)=h^a\chi h^bp$ the momentum kernel, with the Fourier
measure of Section~1, is $|k|^a\widehat\chi(k-l)|l|^b
1_{0<|l|\le\lambda}$ (up to the fixed transform normalization).
For the powers in the following table,
\begin{equation}\label{ir:kernel}
 \|C(a,b)\|_2^2
 \le C_{a,b}\lambda^{d+2b}.
\end{equation}
Indeed the inner integral
$\int |k|^{2a}|\widehat\chi(k-l)|^2\,\dd^dk$ is uniformly
bounded for $|l|\le1$: $a\ge-1>-d/2$ at zero and
Schwartz decay at infinity. The remaining integral is
$\int_{|l|\le\lambda}|l|^{2b}\,\dd^dl
=|\mathbb S^{d-1}|\lambda^{d+2b}/(d+2b)$, with $b\ge-1$.
Constants absorb Fourier normalization.

For $X=h^r\chi h^{-r}p$, $r=\pm1/2$, every entry gives the
exponents $(a,b)$ of $C(a,b)$; a superscript $*$ means the adjoint
of that entire kernel with those exponents.
\begin{center}
\small
\begin{tabular}{lccc}
\hline
Operator & General exponents & $r=-1/2$ & $r=1/2$\\
\hline
$X$ & $(r,-r)$ & $(-1/2,1/2)$ & $(1/2,-1/2)$\\
$X^*$ & $(r,-r)^*$ & $(-1/2,1/2)^*$ & $(1/2,-1/2)^*$\\
$K(X)$ & $(r-1/2,1/2-r)$ & $(-1,1)$ & $(0,0)$\\
$h^{1/2}K(X)$ & $(r,1/2-r)$ & $(-1/2,1)$ & $(1/2,0)$\\
$h^{1/2}K(X)^*$ & $(r-1/2,1-r)^*$ & $(-1,3/2)^*$ & $(0,1/2)^*$\\
$K(X^*)$ & $(r+1/2,-r-1/2)^*$ & $(0,0)^*$ & $(1,-1)^*$\\
$h^{1/2}K(X^*)$ & $(r+1/2,-r)^*$ & $(0,1/2)^*$ & $(1,-1/2)^*$\\
$h^{1/2}K(X^*)^*$ & $(r+1,-r-1/2)$ & $(1/2,0)$ & $(3/2,-1)$\\
\hline
\end{tabular}
\end{center}
These identities follow by multiplying the powers on spectral
cores and taking the indicated adjoints. By \eqref{ir:kernel}
every indicated Hilbert--Schmidt norm is $O(\delta)$, and in
particular the operator norms of the two relative conjugations
are $O(\delta)$. The smallest power is $-1$ on either side.

To establish actual domains, truncate inputs and outputs to
spectral annuli avoiding zero and infinity. The truncated kernels
and each indicated weighted kernel converge in Hilbert--Schmidt
norm by dominated convergence. For fixed input on an annulus,
the identities with output truncations pass to the closed
operator $h^{1/2}$; the bounded left-weighted kernel extension
then extends this domain identity to all inputs by closedness.
In particular $K(X),K(X)^*,K(X^*),K(X^*)^*$ map all of
$\mathcal H$ into $\mathcal V$ and the table gives their actual
left-weighted operators. On the spectral core
$Xh^{1/2}x=h^{1/2}K(X)x$; approximation in the graph norm of
$\mathcal V$ proves this for all $x\in\mathcal V$.
Equivalently $X$ preserves $\mathcal D$ and
$h^{-1/2}Xf=K(X)h^{-1/2}f$ there. The same assertion
holds for $X^*$ using the independent adjoint rows.
Thus \eqref{ir:uv} gives
\begin{equation}\label{ir:small}
 \|u\|_{\mathcal I}+\|v\|_{\mathcal I}\le C\delta.
\end{equation}

We record the product and inversion rules to control the subsequent
completion without a formal unbounded conjugation. For two
perturbations in the indicated class,
$K(XY)=K(X)K(Y)$: apply the graph-domain identities
successively to $x\in\mathcal V$, using $K(Y)x\in\mathcal V$.
For the forward left-weighted norm use
$\|h^{1/2}K(X)\|_2\|K(Y)\|$; for the adjoint left-weighted
norm use $\|h^{1/2}K(Y)^*\|_2\|K(X)\|$.
Apply the same two rules in reverse order to $Y^*X^*$.
Ordinary Hilbert--Schmidt and relative operator norms use
the usual product bounds. Thus
$\|XY\|_{\mathcal I}\le C\|X\|_{\mathcal I}\|Y\|_{\mathcal I}$.
Multiplication on either side by $p$ or $q$ preserves the
bounds and domains since these projections commute with $h$.
Series converging in these norms retain the graph-domain identities
and actual left-weighted operators by closedness. In particular
for small $\|X\|_{\mathcal I}$, the Neumann series yields
$(I+X)^{-1}-I=O_{\mathcal I}(\|X\|_{\mathcal I})$.
Its relative conjugation is $(I+K(X))^{-1}$, which preserves
$\mathcal V$ since its difference from the identity is
$-K(X)(I+K(X))^{-1}$ and the correction maps into $\mathcal V$.
It follows that the inverse preserves $\mathcal D$ as well.
The same reasoning applies to the adjoint inverse.

\paragraph{Exact canonical completion.}
Extend $V_0^*U$ from $p\mathcal H$ by the identity on
$q\mathcal H$:
\[
 M=V_0^*U+q=I+pu+v^*p+v^*u .
\]
It commutes with $p$ and is invertible for small $\lambda$,
with $M^{-1}-I=O_{\mathcal I}(\delta)$. Let
$U'=UM^{-1}$, so $U'p=U'$ and $V_0^*U'=p$. Define
\begin{equation}\label{ir:T}
 T=U'+(I-U'V_0^*)q.
\end{equation}
Direct multiplication gives $Tp=U'$, $V_0^*T=p$ and
\[
 T-I=U'-p-U'V_0^*q.
\]
Since $U'-p=uM^{-1}+p(M^{-1}-I)$ and $V_0^*q=v^*q$,
this difference is $O_{\mathcal I}(\delta)$. In particular
$T$ is bounded and invertible for small $\lambda$. More
importantly, its hard diagonal correction is exactly
\begin{equation}\label{ir:hard}
 q(T-I)q=-quM^{-1}v^*q=O_{\mathcal I}(\delta^2).
\end{equation}
The adjoint has the same bound. With $X=T-I$,
$(I+X)^{-1}-I=-X+X^2(I+X)^{-1}$, so the hard diagonal
bound holds also for the inverse and inverse adjoint.
Thus $T,T^*,T^{-1},T^{-*}$ differ from the identity by
$O_{\mathcal I}(\delta)$ overall and by $O_{\mathcal I}(\delta^2)$
after sandwiching by $q$.

The real symplectic map of quadrature tests is
\begin{equation}\label{ir:S}
 S(f,g)=(Tf,T^{-*}g).
\end{equation}
The symplectic form is preserved by $T^*T^{-*}=I$;
the map and its inverse preserve $\mathcal D\oplus\mathcal D$.
The creation-mixing coefficient is $(T-T^{-*})/2$, with
complex conjugation on complex annihilation tests, and it is
Hilbert--Schmidt. The Shale criterion \cite{shale} therefore
implements $S$ and its inverse by unitary conjugations in the
same Fock representation. This ordinary implementation
criterion alone would not give the energy comparison.

\paragraph{Exact local commutant identity.}
For a local field test $f=h^{-1/2}a$ and local momentum
test $g=h^{1/2}b$, where $a,b\in C_c^\infty(B_R)$ are real,
\[
 V_0^*f=p h^{-1/2}(1-\chi)a=0,\qquad
 U^*g=p h^{1/2}(1-\chi)b=0 .
\]
These follow by the kernel/domain identities or pairing
against spectral-core soft vectors. The $h^{-1/2}$ on the
local function is legitimate, and $\chi=1$ on its support.
Since $U'^*g=0$, the canonical identities imply
\begin{equation}\label{ir:local}
 pT^{-1}f=V_0^*f=0,\qquad pT^*g=U'^*g=0 .
\end{equation}
Consequently $S^{-1}$, not $S$, sends every original local
Weyl argument into $q\mathcal D\oplus q\mathcal D$. These are
exact orthogonality identities, not a claim that momentum
cutoff is locality. There is no tensor factorization at the
spatial boundary; the subsequent factorization is the
ordinary complex mode split $p\mathcal H\oplus q\mathcal H$.

\subsection{Second-order energy comparison on the relaxation}
\label{ir:estimate}

Let $(\Gamma,\alpha)$ be a relaxed covariance with
$E=\Tr\Gamma$, $E_p=\Tr(p\Gamma p)$,
$E_q=\Tr(q\Gamma q)=E-E_p$. It need not be feasible for the
local constraint for the following energy inequalities.
Under pullback by $S$, substitution of $Q$ and $P$ gives
$a(f)\mapsto a(A_0f)+a^\dagger(B_0f)$ on real tests, where
\[
 A_0=\tfrac12(T+T^{-*}),\qquad B_0=\tfrac12(T-T^{-*}).
\]
Define the weighted coefficients
\[
 A=h^{-1/2}A_0h^{1/2}=I+L,\qquad
 B=h^{-1/2}B_0h^{1/2}.
\]
They preserve $\mathcal V$ with the domain identities above. We have
\begin{equation}\label{ir:coeff}
 \|L\|+\|B\|+\|h^{1/2}L\|_2+\|h^{1/2}B\|_2
 +\|h^{1/2}L^*\|_2+\|h^{1/2}B^*\|_2=O(\delta),
\end{equation}
and the corresponding six quantities for $qLq,qBq$ are
$O(\delta^2)$. The same statements hold for the inverse
pullback, using $T^{-1}$ in place of $T$.

Choose a real orthonormal graph-core basis adapted to $p,q$;
one can partition the positive spectrum into annuli with
ratio at most two, split at $\lambda$, and use real bases
in the resulting bands. On a real basis vector $e_i$ the
new normal variance is
\[
 \Gamma[Ae_i]+\Gamma[Be_i]+\|h^{1/2}Be_i\|^2
                  +2\operatorname{Re}\alpha(Ae_i,Be_i).
\]
The reverse moment supplies the vacuum term with a plus sign,
and the two cross terms are the anomalous pairing and its
conjugate. Positivity of the transformed moments follows
from the symplectic map on $\mathcal D$; the transformed normal
form is bounded by $C(E+1)\|x\|^2$ on $\mathcal V$ by
\eqref{ir:cs} and \eqref{ir:coeff}, using polarization also
for complex tests. The full diagonal sum is finite since
the sums of the two normal terms are bounded by $\|A\|^2E$,
$\|B\|^2E$, the vacuum term by $\|h^{1/2}B\|_2^2$, and the
pairing sum by Cauchy--Schwarz in \eqref{ir:cs}. Thus the
positive normal form extends to a trace-class
$\Gamma'$ and the transformed covariance is a legitimate
weighted covariance. In particular its hard energy is
\begin{equation}\label{ir:energyq}
 E_q(S)=\sum_{e_i\in q\mathcal H}
 \bigl(\Gamma[Ae_i]+\Gamma[Be_i]+\|h^{1/2}Be_i\|^2
             +2\operatorname{Re}\alpha(Ae_i,Be_i)\bigr).
\end{equation}
This is a trace identity on the relaxed form domain: no
normality or finite-number assumption was used.

We claim the uniform estimate
\begin{equation}\label{ir:qbound}
 E_q(S)\le E_q+C\delta\sqrt{E_p(E+1)}+C\delta^2(E+1).
\end{equation}
First expand $A=I+L$. Since
$\sum_q\Gamma[pLq e_i]\le\|pLq\|^2 E_p$ and
$\sum_q\Gamma[qLq e_i]\le\|qLq\|^2 E_q$, one has
\begin{align*}
 \sum_q\Gamma[Le_i]&\le C(\delta^2 E_p+\delta^4E_q),\\
 \left|\sum_q\Gamma(e_i,Le_i)\right|
 &\le C\sqrt{E_q}(\delta\sqrt{E_p}+\delta^2\sqrt{E_q}).
\end{align*}
Here the second bound is the trace Cauchy--Schwarz
inequality, and the first follows by splitting $Le_i$
into soft and hard parts. The $B$ normal term and its
vacuum term are bounded in sum by $C\delta^2(E+1)$.
For $\alpha(Le_i,Be_i)$, use \eqref{ir:cs} in the
summation:
\[
 \sum_q|\alpha(Le_i,Be_i)|
 \le \Big(\sum_q\Gamma[Le_i]\Big)^{1/2}
      \Big(\sum_q\Gamma[Be_i]+\sum_q\|h^{1/2}Be_i\|^2\Big)^{1/2}
 \le C\delta^2(E+1).
\]
For $\alpha(e_i,qBq e_i)$ the same inequality gives
\[
 \sum_q|\alpha(e_i,qBq e_i)|
 \le \sqrt{E_q}
      \big(\|qBq\|^2E_q+\|h^{1/2}qBq\|_2^2\big)^{1/2}
 \le C\delta^2(E+1).
\]

\paragraph{The weighted soft--hard anomalous transpose.}
The remaining pairing must put the soft argument on the
annihilation side of \eqref{ir:cs}. If $(f_j)$ is the real
basis of $p\mathcal H$, then
\begin{equation}\label{ir:transpose}
 \sum_{e_i\in q\mathcal H}\alpha(e_i,pBq e_i)
 =\sum_{f_j\in p\mathcal H}\alpha(f_j,qB^*p f_j).
\end{equation}
This uses symmetry of $\alpha$ and reality of $B$, not
reality of the covariance. Crucially $B^*$ is the adjoint
of the \emph{weighted} operator: on spectral cores and
by bounded extension
$B^*=h^{1/2}B_0^*h^{-1/2}$, not
$h^{-1/2}B_0^*h^{1/2}$. Its left vacuum weight
$h^{1/2}qB^*p$ is among the adjoint-weighted bounds in
\eqref{ir:coeff}.

To justify \eqref{ir:transpose}, let $p_n,q_n$ exhaust
finite subsets of the corresponding real bases within
finitely many of the annular bands. They are subordinate
to $p,q$, but need not commute with $h$. On a band
$a<h\le2a$ both conjugations
$h^{1/2}p_nh^{-1/2}$ and $h^{-1/2}p_nh^{1/2}$
have norm at most $\sqrt2$ (and likewise for $q_n$).
The same bounds hold across the orthogonal bands.
These conjugated projections converge strongly on their
sectors to identity, first on finitely many bands, then
by uniform boundedness on the whole sector. The original
projections converge in the graph norm on $\mathcal V$
by the same argument. For finite rectangular subsets the
transpose is exactly the finite identity
\[
 \sum_{i,j}\langle f_j,B e_i\rangle\alpha(e_i,f_j)
 =\sum_{j,i}\langle e_i,B^*f_j\rangle\alpha(f_j,e_i).
\]
Both limiting single-index series in \eqref{ir:transpose}
are absolutely convergent by \eqref{ir:cs}, finite trace
and the corresponding forward or adjoint left-weighted
Hilbert--Schmidt bound. For example, let $X=pBq$.
The error from removing $p_n$ on the second argument
on the left is bounded by $\sqrt{E_q}$ times
\[
 \left(\|\Gamma^{1/2}(p-p_n)X\|_2^2+
              \|h^{1/2}(p-p_n)X\|_2^2\right)^{1/2}.
\]
The first norm tends to zero on taking adjoints and
using strong convergence on the Hilbert--Schmidt operator
$\Gamma^{1/2}$. The second tends to zero because it is
the norm of
$(p-h^{1/2}p_nh^{-1/2})h^{1/2}X$, with uniformly
bounded strongly convergent conjugations acting on a
Hilbert--Schmidt operator. The same proof for $X^*=qB^*p$
and $q_n$ treats the other side. Removal of the first
index projections follows by absolute convergence.
This proves \eqref{ir:transpose} on the actual graph
domains, without ever tracing the vacuum operator $h$.

Use \eqref{ir:cs} now with the soft argument first:
\begin{align}
 \left|\sum_j\alpha(f_j,qB^*p f_j)\right|
 &\le \sqrt{E_p}
    \big(\|qB^*p\|^2 E_q+\|h^{1/2}qB^*p\|_2^2\big)^{1/2}
 \notag\\
 &\le C\delta\sqrt{E_p(E+1)}.
 \label{ir:pair}
\end{align}
This is the essential use of the adjoint-weighted ideal;
a forward vacuum estimate without transposition would
not control the error by the removed energy $E_p$.
Together with the preceding normal and pairing bounds,
\eqref{ir:pair} proves \eqref{ir:qbound}.
It also proves that estimate for $S^{-1}$ with its
own inverse coefficients, by \eqref{ir:hard} and
\eqref{ir:coeff} for the inverse.

\paragraph{Vacuum replacement and inverse comparison.}
For a covariance $\varpi$ on the test Weyl system, pull
it back by $S$. Retain the $q$-sector restriction of
$\varpi\circ S$ and take its product with the vacuum on
$p$; denote the resulting centered covariance by $\tau$,
with weighted hard energy $F=E_q(S)$. All soft normal
and soft anomalous correlations of this product vanish.
Because $p,q$ commute with $h$, its full weighted energy
is precisely $F$. Pull back by $S^{-1}$. On the hard
sector \eqref{ir:qbound} with $E_p(\tau)=0$ bounds
the energy by $F+C\delta^2(F+1)$. On the soft sector
use the inverse coefficients in the same diagonal
identity as \eqref{ir:energyq}: for a soft $e_i$,
$\Gamma_\tau[Ae_i]=\Gamma_\tau[Le_i]$ because
$\Gamma_\tau$ annihilates $p\mathcal H$. The sum of
the two normal terms and the vacuum term is therefore
$O(\delta^2(F+1))$, by \eqref{ir:coeff}.
Similarly $\alpha_\tau(Ae_i,Be_i)=\alpha_\tau(Le_i,Be_i)$
and its absolute sum has the same bound by
\eqref{ir:cs}. Thus the full repaired weighted energy
is at most $F+C\delta^2(F+1)$.
Substitute \eqref{ir:qbound} and use $E_p\le E$,
$F+1\le C'(E+1)$ for sufficiently small $\lambda$.
We obtain
\begin{equation}\label{ir:repair}
 E_{\rm rep}\le E-E_p+C\delta\sqrt{E_p(E+1)}
                         +C\delta^2(E+1).
\end{equation}
This compares the full global free energy. The negative
term is the exact deleted soft energy; all hard diagonal
changes, including those of the inverse, were held to
second order.

\subsection{Normal repair and identification of the infima}
\label{ir:normal}

We first recall the finite-particle-trace representation
argument underlying Lemma~\ref{lem:rep}, as it is used here
without a positive mass. Given a centered ordinary
admissible covariance with positive trace-class particle
matrix $\gamma$, the unweighted CCR inequalities (the
same as \eqref{ir:cs} with vacuum norm $\|y\|$)
give a bounded anomalous form. Compress to finitely
many complex modes of an orthonormal basis. The finite-mode
uncertainty condition gives a Gaussian density and these
densities have consistent marginals by their characteristic
functions. Embed each by vacuum in the other modes.
For $m>n$ the probability $\epsilon$ of nonvacuum in
the modes $n+1,\ldots,m$ is at most
$\Tr((P_m-P_n)\gamma)$, since that event implies
at least one particle there. If $\Pi$ is their vacuum
projection, projection of the $m$-mode state $\rho_m$
changes it in trace norm by at most $2\sqrt{\epsilon}+\epsilon$:
bound the off-diagonal vacuum/nonvacuum blocks by
trace Cauchy--Schwarz and the discarded positive block
by its trace. The first-$n$ marginal of $\Pi\rho_m\Pi$
differs from the prescribed $n$-mode marginal by a
positive discarded block of trace $\epsilon$.
The embedded states are thus trace-norm Cauchy, since
the tail particle trace tends to zero. Their limit is
a positive trace-one density, with the desired
finite-mode characteristic and therefore, by strong
Weyl continuity and bounded covariance, the characteristic
on all modes. This establishes global normality in Fock
space, not merely a statement about a local algebra
(cf.~the Gaussian covariance characterization
\cite{bhatgauss}). Means and second moments follow from
the Gaussian characteristic. If the energy-weighted
particle trace is finite, the actual mean $H_0$ equals
that trace by the sectorwise graph-core energy identity
at the start of Section~\ref{ir:relaxation}. This argument
does not require compact spatial resolvent.

Apply this construction to the hard covariance of
$\varpi\circ S$ in Section~\ref{ir:estimate}. Since
$q\mathcal D=q\mathcal H$ and $h\ge\lambda$ there,
\[
 \gamma_q=h^{-1/2}q\Gamma' q h^{-1/2},
 \qquad \Tr\gamma_q\le \lambda^{-1}F .
\]
This is an ordinary positive trace-class operator on
$q\mathcal H$: substitute $x=h^{-1/2}f\in q\mathcal V$
for $f\in q\mathcal H$ into the weighted forms, so
the anomalous form and the uncertainty condition also
have their ordinary unweighted meanings. The preceding
finite-trace construction gives an actual centered
normal Gaussian density $\rho_q$ on $\mathcal F(q\mathcal H)$
with weighted energy $F$. The product
$\tau=|0_p\rangle\langle0_p|\otimes\rho_q$ is a
normal density in the mode factorization of the original
Fock space. The inverse Shale implementation now realizes
$\tau\circ S^{-1}$ as a centered normal Gaussian density
on that same space. Its covariance on $\mathcal D$ is
exactly the repaired one already computed. The finite
normal-variance sum in a real graph-core basis implies
that its actual expectation of $H_0$ is the weighted
energy in \eqref{ir:repair}, by the converse
sectorwise energy-domain argument. Its expected
particle number is also finite: the product state has
finite particle trace and, in the unweighted annihilation
formula for the inverse map, the diagonal coefficients
are bounded and the creation coefficient is
Hilbert--Schmidt; the same Cauchy--Schwarz sum with
vacuum norm $\|f\|$ bounds the transformed number.

For exactness of the local restriction, write $W(z)$ for the
Weyl operator of the quadrature test $z$ and take any local
Weyl test $z=(f,g)$. By \eqref{ir:local},
$S^{-1}z$ has no component in the soft sector. Hence
\[
 (\tau\circ S^{-1})(W(z))
 =(\varpi\circ S)(W(S^{-1}z))=\varpi(W(z)),
\]
where the notation for pullback means composition with
the Weyl automorphism of the test map. The product with
soft vacuum has not changed the evaluation at $S^{-1}z$.
In particular if $\varpi$ is a relaxed feasible covariance,
the right hand side is exactly the thermal Weyl
characteristic for every such test. The repaired state
is normal, and the target restriction is normal as
proved by the compactly cutoff coherent extension.
Products of local Weyls are scalar multiples of Weyls,
and the Cauchy-data Weyls generate the double-cone
von Neumann algebra by the time-slice property.
Thus equality on them extends by normality and
ultraweak density to the \emph{whole} local algebra.
There is no limiting tolerance in the local constraint
at any fixed $\lambda$.

Since $\delta\to0$ as $\lambda\to0$ for $d>2$,
\eqref{ir:repair} gives $E_{\rm rep}\le E+o(1)$
for each finite $E$ (uniform over bounded energy).
Taking the relaxed minimizer as input proves
$E_G\le E_{\rm rel}$ and, with \eqref{ir:order},
establishes \eqref{ir:equality}. In particular it is
not necessary, and generally would not be legitimate,
to replace each normal infinite-number input by a
normal Gaussian at its unchanged global covariance.
The repair changes global covariance while preserving
the exact full local state.

\subsection{Optimality-induced infrared control and attainment}
\label{ir:attain}

Take any relaxed optimum, with $E=E_{\rm rel}$.
The repaired density is feasible at every small spectral
cutoff, so its energy is at least $E$. Inequality
\eqref{ir:repair} consequently gives
\[
 E_p\le C\delta\sqrt{E_p(E+1)}+C\delta^2(E+1).
\]
Young's inequality absorbs half of $E_p$ from the
first term on the right. This proves \eqref{ir:tail}
uniformly for every relaxed optimum. It is an optimality
comparison, not a general number bound on energy
sublevels or on all minimizing sequences.

For $\lambda_j=\lambda_0 2^{-j}$, $j\ge0$, let
$r_j=1_{(\lambda_{j+1},\lambda_j]}(h)$.
The contribution to the unweighted particle trace on
this band is
\begin{align}
 \|h^{-1/2}r_j\Gamma^{1/2}\|_2^2
 &=\Tr(h^{-1/2} r_j\Gamma r_j h^{-1/2})\notag\\
 &\le \lambda_{j+1}^{-1}\Tr(r_j\Gamma)
 \le 2C(E+1)\lambda_j^{d-3}.
 \label{ir:dyadic}
\end{align}
Above $\lambda_0$ the trace is bounded by $E/\lambda_0$.
For $d\ge4$ the series in \eqref{ir:dyadic} is
summable. Orthogonality of the spectral outputs makes the
truncated products $h^{-1/2}\Gamma^{1/2}$ Cauchy in
Hilbert--Schmidt norm as the infrared cutoff is removed.
Closedness of $h^{-1/2}$ identifies their limit with
the actual product $Z=h^{-1/2}\Gamma^{1/2}$ on all
$\mathcal H$ (the spectral truncations of
$\Gamma^{1/2}$ converge strongly). Thus
$\gamma=ZZ^*\ge0$ is trace class. On $\mathcal D$ its
quadratic form is
$\gamma[f]=\Gamma[h^{-1/2}f]$, since
$Z^*f=\Gamma^{1/2}h^{-1/2}f$ there.
The anomalous pairing
$\alpha(h^{-1/2}f,h^{-1/2}g)$ extends boundedly
from $\mathcal D$ by \eqref{ir:cs} with the particle
form $\gamma$ and the ordinary vacuum norm;
symmetry and full uncertainty positivity survive density.
The finite-trace normal construction of
Section~\ref{ir:normal} realizes this entire covariance
in the original Fock space. Substituting
$f=h^{1/2}x$ for $x\in\mathcal V$ recovers exactly
the weighted particle form $\Gamma$, so its actual
energy is $E_{\rm rel}$ by the graph-core trace
identity. Its whole local restriction is thermal by
the Gaussian characteristic and normality argument.
This proves attainment and completes the proof of
Theorem~\ref{ir:theorem} for $d\ge4$.

For $d=3$, \eqref{ir:tail} gives an $O(\lambda)$
soft energy tail but \eqref{ir:dyadic} then gives only
an $O(1)$ upper bound per low-frequency shell. It
does not establish a finite unweighted trace, nor does
it imply divergence of that trace for the actual optimizer.
Thus the relaxed minimum and equal exact infima hold in
$d=3$, but neither normal attainment nor nonattainment
is proved there. A possible normal non-Gaussian optimum
could have infinite expected particle number; no
contradiction regarding such a state follows from
weighted covariance extraction.

Finally, global Fock normality here follows from
unweighted trace-class reconstruction, not from
local covariance matching or the energy trace alone.
The general distinction between local and global
quasifree representation equivalence is important
\cite{ir-araki-yamagami}; no change of representation
has been used as a feasible competitor. Combined with
Theorem~\ref{gapless}, the four pure/mixed and
unrestricted/Gaussian massless infima are now equal
for this centered thermal target in $d\ge3$. This
does not establish the existence of a \emph{pure}
minimizer in any of these massless dimensions.
The $d\ge4$ minimizer asserted here may be mixed, and
no uniqueness is claimed. The result does not take a
uniform massless limit of any positive-mass estimate
and does not determine the massless surface excess.

\section{All-state surface lower bound and limitations}\label{sec:surface-lower}
We return here to the fixed positive-mass thermal model and give the all-state surface lower estimate used in the main theorem.
Write the normal-ordered energy and flux as
$e=\tfrac12:(\pi^2+|\nabla\phi|^2+m^2\phi^2):$,
$j_i=-\tfrac12:(\pi\partial_i\phi+\partial_i\phi\,\pi):$.
Choose a real smooth sampler $b$ with $\int b(u)^2\,\dd u=1$, supported on
$(-1,1)$, and smoothly increasing temporal width
$\ell_R(x)=t_0+a_0 p(|x|-R)$, with $0<a_0<1$,
$p=0$ on the negative half-axis, $0\le p'\le1$ and
$p(u)=u-c_p$ at large $u$. Conservation gives the energy
identity on the finite-particle Schwartz core
\[
 \langle H\rangle=\int \ell_R^{-1}b(t/\ell_R)^2
 \langle e-(t/\ell_R)\nabla\ell_R\cdot j\rangle
 \,\dd t\,\dd^dx.
\]
It is obtained by integration against the primitive of
$\ell_R^{-1}b(t/\ell_R)^2$; the spatial boundary term
vanishes for Schwartz wave packets because the cone slope
is strictly below one. With $\nu=(t/\ell_R)\partial_r\ell_R$,
the integrand before the sampler is
\[
 \tfrac{1+\nu}{4}:(\pi+\partial_r\phi)^2:
 +\tfrac{1-\nu}{4}:(\pi-\partial_r\phi)^2:
 +\tfrac12:|\nabla_\perp\phi|^2:
 +\tfrac12:m^2\phi^2: .
\]
Componentwise timelike Wick-square inequalities
\cite{fewster,fe} bound the negative cost at a fixed point
by $C_M\ell_R^{1-2M}m^{d+2-2M}$ for $2M>d+2$:
the Fourier transform of each smooth sampler, including
the factors $\sqrt{1\pm(t/\ell_R)\partial_r\ell_R}$,
decays uniformly faster than any inverse power of
$\ell_R(\alpha+\omega)$, and the derivative-field
spectral weight is at most $C\omega$. Integrating outside
a fixed-width inner collar of $B_R$ gives $O(A_R)$.
Use a smooth spatial cutoff $h_R$ in the remaining
interior whose time sampling lies strictly in the
diamond. The core inequality is
$H\ge S_R-C A_R$, where $S_R$ is the compactly smoothed
interior energy. Both sides extend as energy forms:
the number-conserving quadratic term of $S_R$ is bounded
relative to $H$ by Cauchy--Schwarz of the local
field derivatives and Parseval; the pair terms have
smooth time-smearing kernels with rapid decay in the
sum of the two positive frequencies, and are bounded
forms relative to $N+1\le H/m+1$. Thus the core inequality
extends to all normal finite-mean-energy states.
Spatially mollified Cauchy fields of $S_R$ lie inside
the exact local algebra, giving the thermal expectations
by equality of characteristic functions and the same
form convergence. It follows that
$\langle S_R\rangle=\rho_\beta\int h_R
=\rho_\beta|B_R|-O(A_R)$, proving the inherited bound.
This argument does not require an exterior Hadamard
assumption. Locally normal thermal equilibrium has a separate
thermodynamic precedent \cite{bj}; it does not provide the
constrained minimization or the squeezing gain here.

The present results imply a strict deficit of the true
minimum relative to the \emph{exact} classical-displacement
surface cost, even though the local marginal itself is
Gaussian. They do not imply that the signed surface excess
of the unrestricted minimum is positive, zero or negative,
or that its normalized limit exists. The attaining quasifree state need not be unique and is necessarily
mixed for large balls by Theorem~\ref{pure}. The remote purification theorem bounds the cost of unrestricted pure non-Gaussian extensions by a single mass above the mixed minimum and establishes the pure Gaussian bulk asymptotic exactly. The construction
uses the exact continuum field and exact marginal; it is
not a protocol with a local preparation-time, work, or
instrumentation budget. Fixed positive mass and temperature are essential to the earlier massive bounds; their constants have not been made uniform in singular limits. The separate gapless results address the massless model directly,
not a uniform limit of the massive estimates.
Theorem~\ref{ir:theorem} identifies the exact massless thermal
energy infima and establishes normal attainment for spatial $d\ge4$.
For $d=3$ only equality of infima and attainment of the weighted
relaxation are proved; global normal attainment is unresolved.
The massless pure/mixed infimum equality does not imply pure
attainment, and the massless signed surface excess is not determined.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.


\small
\begin{thebibliography}{10}
\bibitem{bach} V. Bach, S. Breteaux, H. K. Kn\"orr and E. Menge,
\emph{Generalized One-Particle Density Matrices and Quasifree
States}, arXiv:1304.7995 (2013); revised journal version,
J. Math. Phys. \textbf{55}, 012101 (2014).
\bibitem{fewster} C. J. Fewster, \emph{A general worldline quantum
inequality}, Class. Quantum Grav. \textbf{17}, 1897 (2000);
arXiv:gr-qc/9910060.
\bibitem{fe} C. J. Fewster and S. P. Eveson,
\emph{Bounds on negative energy densities in flat spacetime},
Phys. Rev. D \textbf{58}, 084010 (1998);
arXiv:gr-qc/9805024.
\bibitem{bj} D. Buchholz and P. Junglas, \emph{Local properties of equilibrium states and the particle spectrum in quantum field theory}, Lett. Math. Phys. \textbf{11}, 51--58 (1986); doi:10.1007/BF00417464.
\bibitem{botero} A. Botero and B. Reznik, Modewise entanglement of Gaussian states, Phys. Rev. A \textbf{67}, 052311 (2003); arXiv:quant-ph/0209026.
\bibitem{shale} D. Shale, Linear symmetries of free boson fields, Trans. Amer. Math. Soc. \textbf{103}, 149--167 (1962); see also E. Langmann, Cocycles for Boson and Fermion Bogoliubov Transformations, arXiv:hep-th/9305014.
\bibitem{bhatgauss} B. V. R. Bhat, T. C. John and R. Srinivasan, Infinite mode quantum Gaussian states, arXiv:1804.05049, Theorem 3.17.
\bibitem{namgapless} P. T. Nam, M. Napiorkowski and J. P. Solovej, Diagonalization of bosonic quadratic Hamiltonians by Bogoliubov transformations, arXiv:1508.07321.
\bibitem{ir-araki-yamagami} H. Araki and S. Yamagami,
\emph{On quasi-equivalence of quasifree states of the canonical
commutation relations}, Publ. Res. Inst. Math. Sci.
\textbf{18}, 703--758 (1982);
doi:10.2977/prims/1195183576.
\end{thebibliography}
\end{document}